\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools}
\usepackage[a4paper,left=29mm,right=29mm,top=27mm,bottom=26mm]{geometry}
\usepackage[expansion=false]{microtype}
\usepackage{xcolor,needspace,tikz}
\usetikzlibrary{arrows.meta,decorations.pathreplacing}
\usepackage{hyperref}
\usepackage[figure]{hypcap}
\definecolor{links}{HTML}{0057B8}
\hypersetup{colorlinks=true,linkcolor=links,citecolor=links,urlcolor=links,pdftitle={Power growth when every nonzero orbit is dense},pdfauthor={Yaashaa Golovanov},pdfsubject={M\"uller's Problem 3.8 (2026-12-25a)},pdfkeywords={Hypercyclic vector, invariant subset, power growth, essential norm}}
\allowdisplaybreaks[1]
\newtheorem{theorem}{Theorem}[section]
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\numberwithin{equation}{section}
\newcommand{\C}{\mathbb C}
\newcommand{\E}{\mathbb E}
\newcommand{\cT}{\mathcal T}
\newcommand{\cB}{\mathcal B}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\ran}{\operatorname{ran}}
\newcommand{\codim}{\operatorname{codim}}
\renewcommand{\Re}{\operatorname{Re}}
\makeatletter
\renewcommand{\@setauthors}{
  \begin{center}
  \normalsize\authors\par
  \vspace{5pt}
  \small
  AMMOC---An International Math Circle in Honor of\par
  Vladimir Arnold and Jerrold Marsden\par
  \vspace{4pt}
  \href{mailto:golovanov@ammoc.org}{golovanov@ammoc.org}\par
  \href{https://orcid.org/0009-0004-4883-4095}{ORCID 0009-0004-4883-4095}\par
  \end{center}
}
\makeatother
\title[Power growth and dense orbits]{Power growth when every nonzero orbit is dense}
\author{Yaashaa Golovanov}
\date{25 December 2026}
\begin{document}
\begin{abstract}
How fast can the norms of the powers of a bounded linear
operator $T$ grow if every nonzero orbit is dense?
We determine the sharp exponents in all four series of
M\"uller's Theorem~3.7 (Problem~3.8). As we explain in
Section~1, the four conclusions are to be read as assertions
of divergence.

M\"uller and Vr\v{s}ovsk\'y obtained sharp sufficient conditions
for the existence of an orbit tending to infinity.
Their example establishing sharpness has a nontrivial kernel.
We show that their exponents remain sharp even when every
nonzero orbit is required to be dense.

Under this hypothesis, the largest exponent $s>0$ for which
$\sum_{n\ge1}\norm{T^n}^{-s}$ must diverge is $1$ on complex
Banach spaces and $2$ on complex Hilbert spaces.
The respective exponents remain unchanged when the operator
norm is replaced by the infimum of the restriction norms over
closed subspaces of finite codimension in the Banach space
case and by the essential norm in the Hilbert space case.

More generally, on complex $L^p(0,1)$, $1\le p\le2$, the
sharp exponent is $p$ for all three quantities. For each
such $p$ we construct a single operator with every nonzero
orbit dense for which all three series converge for every
$s>p$. Given any nondecreasing sequence $\Psi\ge1$ tending
to infinity, we can choose this operator so that
\[
       \norm{T^n|_M}^p\ge\frac{n+1}{\Psi(n+1)}
\]
for every $n\ge1$ and every closed subspace $M$ of finite
codimension. Weights proportional to $1/h$ at times
$c+hL$, $1\le h\le R$, let us approximate a prescribed
polynomial in $T$ on any given finite set of vectors by
one power of $T$.
\end{abstract}
\maketitle

\section{The exponent question}\label{intro}

Suppose that every nonzero vector has a dense orbit under a bounded
linear operator $T$. Each such orbit comes arbitrarily close to zero.
Yet the unit vector on which a power nearly attains its norm
may change with the power. Can we make the norms tend to
infinity? If so, how large a lower bound can we require at
every time?

Let $X$ be an infinite-dimensional complex Banach space and
let $\cB(X)$ denote its bounded linear operators. For
$T\in\cB(X)$ a vector $x$ is \emph{hypercyclic} for $T$ if
$\{T^nx:n\ge0\}$ is dense in $X$ in norm. The hypothesis that every
nonzero vector is hypercyclic is equivalent to the absence of a
nonempty closed set $F$ other than $\{0\}$ and $X$ with $TF\subseteq F$.
Indeed the closure of each orbit is invariant, and an invariant set
containing $x$ contains its orbit.

For\phantomsection\label{sym:norms} $A\in\cB(X)$ put
\[
 \norm A_\mu=\inf_{\codim M<\infty}\norm{A|_M},\qquad
 \norm A_e=\inf_{K\ {\rm compact}}\norm{A-K},
\]
where $M$ ranges over closed subspaces of finite codimension.
Here $A|_M$ maps $M$ into $X$. We impose no invariance condition
on $M$. Allowing nonclosed subspaces gives the same infimum,
since passage to the closure cannot increase the codimension
and leaves the restriction norm unchanged by continuity.
\begin{theorem}\label{main}
Let\phantomsection\label{sym:loss} $1\le p\le2$. Let $\Phi$ be a nondecreasing sequence on the
positive integers such that
\[
       1\le\Phi(n)\le 1+\log n,\qquad \Phi(n)\longrightarrow\infty .
\]
There is a bounded operator $T$ on complex $L^p(0,1)$ such that
every nonzero vector is hypercyclic for $T$ and
\begin{equation}\label{growth}
        \norm{T^n}_\mu^p\ge\frac{n+1}{\Phi(n+1)}
                              \qquad(n\ge1).
\end{equation}
\end{theorem}

\Needspace{5\baselineskip}
Here $\log$ denotes the natural logarithm. Given any nondecreasing sequence $\Psi\ge1$
tending to infinity, apply the theorem with
$\Phi(n)=\min\{\Psi(n),1+\log n\}$. The same operator then satisfies
both lower bounds. In particular, for $0<a<1/p$, the choice
$\Psi(n)=n^{1-ap}$ gives $\norm{T^n}_\mu\ge(n+1)^a$ for all $n\ge1$.

The bound is from below at every time. In Section~\ref{consequences}
we shall see that the same operator satisfies
$\norm{T^k}\ge2^{\sqrt{k}}-1$ along a sequence $k\to\infty$.

\subsection*{Problem 3.8}
M\"uller asks for the best exponents in his Theorem~3.7
\cite[p.~65]{M}. The same question appears in the online text
\cite[pp.~11--12]{Mr}. We use the complex scalar convention of
the survey \cite[p.~55]{M}. Both versions print convergence
signs in all four assertions. The proof of Theorem~3.7 argues
that failure of the stated conditions would give a power bounded
operator or an orbit tending to infinity in norm. In the series
assertions it is convergence that gives such an orbit. Since a
dense orbit visits each nonempty open ball infinitely often,
we read all four conclusions as divergence. Indeed, deleting any
finite set of orbit points from an open ball leaves a nonempty
open set.

M\"uller and Vr\v{s}ovsk\'y \cite[Introduction]{MV} explicitly
identify their results on escape as answering Problem~3.8. By their
Theorem~3, applied to the sequence of operators $T^n$, the condition
\[
             \sum_{n\ge1}\norm{T^n}^{-p}<\infty
\]
implies the existence of a vector $x$ with $\norm{T^nx}\to\infty$,
where $p=1$ on Banach spaces and $p=2$ on complex Hilbert spaces.
The condition is sharp for this implication. The weighted backward
shift $W$ on $\ell^p$ in their Example~4 has
$\norm{W^n}=(n+1)^{1/p}$ and no orbit tending to infinity.
It kills the first basis vector, whose orbit therefore misses
an open ball. There is a second difficulty with this example.
How much of its growth survives restriction to a subspace of
finite codimension?

Fix $n\ge1$. With the indexing of \cite[Example~4]{MV},
\[
 W^n e_j=\left(\frac j{j-n}\right)^{1/p}e_{j-n}\quad(j>n).
\]
On the closed span $F_N$ of the $e_j$ with $j>N\ge n$, the
norm of $W^n$ is $((N+1)/(N+1-n))^{1/p}$, since the weights
decrease and the images have distinct coordinates. This tends to
one as $N\to\infty$. Every closed subspace of finite codimension meets
$F_n$ in a nonzero vector $x$, and $\norm{W^nx}>\norm x$ since
every surviving weight exceeds one. Thus $\norm{W^n}_\mu=1$,
and no such subspace attains the infimum.

Would the exponents improve if we required \emph{every} nonzero
orbit to be dense, as in Theorem~3.7? Theorem~\ref{main} shows that
the same exponents are sharp even with this requirement. This
includes the two smaller quantities $\norm{T^n}_\mu$ and
$\norm{T^n}_e$. In the two Banach space assertions the common
answer is $1$, and in the two Hilbert space assertions it is $2$.

For comparison of the three quantities we use
\[
                \norm A_\mu\le\norm A_e\le\norm A .
\]
Indeed, given a compact $K$ and $\delta>0$, cover the image of the
unit ball under $K$ by finitely many open balls of radius $\delta$
with centers $u_i$. Choose norm-one functionals $f_i$ with
$f_i(u_i)=\norm{u_i}$. For each unit $x$ in $\bigcap_i\ker(f_i K)$
choose $i$ with $\norm{Kx-u_i}<\delta$. Then
$\norm{u_i}=|f_i(u_i-Kx)|<\delta$ and $\norm{Kx}<2\delta$.
Restriction to this subspace gives
$\norm A_\mu\le\norm{A-K}+2\delta$. Take the infimum over $K$ and
let $\delta$ decrease to zero. The second inequality follows by
taking $K=0$. On Hilbert space the first inequality is an equality,
since for the orthogonal projection $P$ onto $M^\perp$, $AP$ has
finite rank and $\norm{A-AP}=\norm{A|_M}$.

For the shift $W$ above, subtract the finite-rank operator
$W^n P_N$, where $P_N$ retains the first $N$ coordinates.
The difference has norm $\norm{W^n|_{F_N}}$, since $I-P_N$
is a contraction onto $F_N$. Letting $N\to\infty$ gives
$\norm{W^n}_e\le1$. The reverse inequality follows from
$\norm{W^n}_\mu=1$.

\Needspace{13\baselineskip}
\begin{corollary}\label{sharp}
Fix a row of the table. Consider the bounded operators $T$ on
the indicated complex spaces for which every nonzero vector is
hypercyclic. For $0<s\le p$ the series $\sum_{n\ge1}b_n^{-s}$
diverges for every such $T$. For each $p$ there is one such $T$
for which the series in both rows with that $p$ converge for
every $s>p$.
\[
\begin{array}{l@{\qquad}c@{\qquad}c}
 b_n & \text{Theorem 3.7 as printed} & \text{Sharp exponent }p\\ \hline
 \norm{T^n}     \text{ on Banach spaces}  &2/3&1\\
 \norm{T^n}_\mu \text{ on Banach spaces}  &1&1\\
 \norm{T^n}     \text{ on Hilbert spaces} &1&2\\
 \norm{T^n}_e   \text{ on Hilbert spaces} &1/2&2
\end{array}
\]
\end{corollary}

\begin{proof}
Use $0^{-s}=+\infty$. An orbit tending to infinity misses a
neighborhood of zero after finitely many terms. Thus the escape
theorem gives divergence at $p$
for the full norm and hence for each smaller quantity. Convergence
at a smaller positive exponent would force $b_n>1$ eventually
and would give convergence at $p$.

Take $T$ from Theorem~\ref{main} with $\Phi(n)=1+\log n$.
In both rows for this $p$, if $s>p$ and $r=s/p$, then
\[
 \sum_{n\ge1} b_n^{-s}\le
             \sum_{m\ge2}\frac{(1+\log m)^r}{m^r}<\infty .
\]
Indeed $(1+\log m)^r\le m^{(r-1)/2}$ for all sufficiently large $m$,
and $(r+1)/2>1$. The choice of $T$ is independent of $s$.
\end{proof}

On complex Hilbert space, divergence at $2$ for the essential
norm also follows directly
from the earlier Theorem~2.11(ii) of the survey \cite[p.~61]{M}.
Indeed, if $\sum b_n^{-2}<\infty$ for $b_n=\norm{T^n}_e$, choose
strictly increasing positive integers $N_j$ with
$\sum_{n\ge N_j}b_n^{-2}\le 2^{-j}j^{-2}$. Put $a_n=j/b_n$
on $[N_j,N_{j+1})$ and use any positive values before $N_1$.
Then $\sum_{n\ge N_1}a_n^2\le\sum_j 2^{-j}<\infty$, so that
theorem gives a vector with $\norm{T^nx}\ge a_nb_n\to\infty$.

\subsection*{The exponent on a fixed function space}
What is the exponent for $L^p(0,1)$? Fix $1<p<2$.
The lower bound in Theorem~\ref{main} already gives the examples
on $L^p(0,1)$. To go in the other direction we need an orbit
tending to infinity whenever $\sum_n\norm{T^n}^{-p}<\infty$.

A related result of Aug\'e \cite[Theorem~4.5(b)]{Au} gives,
for a nonnilpotent operator on this space, a dense $G_\delta$
set of vectors $x$ for which
$(\norm{T^nx}/\norm{T^n})_n$ belongs to no $\ell^s$ with $0<s<p$.
Nonsummability of the normalized orbit sizes alone does not
exclude returns near zero. There is also a comparison for finite families
of functionals. For $N$ unit functionals
on this $L^p$ space, R\'ev\'esz and Sarantopoulos
\cite[Proposition~1]{RS} obtain a vector in the unit ball at
which all $N$ absolute values are at least $N^{-1/p}$. They
pass to Hilbert space on the span of $N$ norming vectors.
For the infinite sequence below we use a single multiplication
operator. Its weight takes account of the different norms and of
the vectors on which those norms are nearly attained.

\begin{theorem}\label{lpescape}
Let $1<p<2$ and $X=L^p(0,1)$ over $\C$.
If $S_n\in\cB(X)$ and $\sum_{n\ge1}\norm{S_n}^{-p}<\infty$,
there is an $x\in X$ with $\norm{S_nx}\to\infty$.

Consequently, if every nonzero orbit of $T\in\cB(X)$ is dense,
then for each choice
\[
          b_n\in\{\norm{T^n},\ \norm{T^n}_\mu,\ \norm{T^n}_e\}
\]
the series $\sum_{n\ge1}b_n^{-s}$ diverges for $0<s\le p$.
One such $T$ gives convergence for all three choices and every $s>p$.
\end{theorem}
\begin{proof}
Put $m_n=\norm{S_n}>0$. Take unit vectors $u_n$ with
$\norm{S_nu_n}\ge m_n/2$ and, by Hahn--Banach, unit functionals
$f_n$ with $f_n(S_nu_n)=\norm{S_nu_n}$. To apply \cite[Theorem~3(ii)]{MV} on $H=L^2(0,1)$
we want operators with norms at least $m_n^{p/2}/2$.
Suppose that a bounded map $V:H\to X$ takes $h_n$ to $u_n$.
Testing $S_nV$ on $h_n$ would give the required bound if
$\norm{h_n}_2\le m_n^{1-p/2}$.

Write $\beta=1/p-1/2$. By H\"older's inequality,
multiplication by $w^\beta$ maps $H$ to $X$ for any positive
integrable $w$, since $1/p=\beta+1/2$. For $h_n=w^{-\beta}u_n$ we want
\[
        w^{-2\beta}|u_n|^2\le m_n^{2-p}|u_n|^p.
\]
Since $2p\beta=2-p$, it suffices to have
$w\ge m_n^{-p}|u_n|^p$ for every $n$. We may therefore take
\[
     w=1+\sum_{n\ge1}m_n^{-p}|u_n|^p,\qquad Vh=w^\beta h .
\]
Indeed, $\int_0^1 w=1+\sum_n m_n^{-p}<\infty$ by Tonelli's
theorem, and $\norm{Vh}_p\le\norm w_1^\beta\norm h_2$.
Where $u_n\ne0$, the inequality for $w$ gives
$w^{-2\beta}\le m_n^{2-p}|u_n|^{p-2}$.
Multiplying by $|u_n|^2$ gives the required pointwise estimate,
which also holds where $u_n=0$. Integrating, we obtain
$\norm{h_n}_2^2\le m_n^{2-p}$ and $Vh_n=u_n$.

Fix a unit $e\in H$. To have both domain and range equal to $H$
put $A_nh=f_n(S_nVh)e$. Then
\[
 \norm{A_n}\ge\frac{\norm{A_nh_n}}{\norm{h_n}_2}
 \ge\frac{m_n^{p/2}}2,\qquad
 \sum_n\norm{A_n}^{-2}\le4\sum_n m_n^{-p}<\infty .
\]
By \cite[Theorem~3(ii)]{MV} there is a single $h\in H$ with
$\norm{A_nh}\to\infty$. Thus $x=Vh$ satisfies
$\norm{S_nx}\ge\norm{A_nh}\to\infty$.

Apply the implication to $S_n=T^n$. Density rules out escape.
The argument of Corollary~\ref{sharp} now gives divergence for
all three choices of $b_n$, since
$\norm{T^n}_\mu\le\norm{T^n}_e\le\norm{T^n}$.
For convergence use Theorem~\ref{main} with $\Phi(n)=1+\log n$
and the same series comparison as in that corollary.
\end{proof}

The proof of Corollary~\ref{sharp} gives the same conclusions
for all three series on $L^1(0,1)$ and $L^2(0,1)$ at $p=1$ and $p=2$,
respectively.

\subsection*{Origins of the investigation and related work}
In my working notes of 26 October 2026 I had entered Problem~3.8 as
settled over $\C$. How, then, did I come back to it?

I have related in \cite[Section~1]{G} how I came to work on the
questions of Mostafa Mbekhta and Vladimir M\"uller side by side sometimes in 2018. 
What occupied me in connection with Problem~3.8 was the question
M\"uller and Vr\v{s}ovsk\'y had left for real Hilbert spaces
\cite[Section~4]{MV}. Let $S$ be a bounded operator on such a space. If
$\sum_{n\ge1}\norm{S^n}^{-2}<\infty$, I could apply their
complex Hilbert space theorem to the complexification $S_{\C}$,
since $\norm{S_{\C}^n}=\norm{S^n}$. This gave me two real vectors
$u,v$ such that
\[
   \norm{S^nu}^2+\norm{S^nv}^2
       =\norm{S_{\C}^n(u+iv)}^2\longrightarrow\infty .
\]
Could I find one real vector whose orbit tended to infinity
in norm? Could I find it in the span of $u$ and $v$?

Until October 2026, I had constructed a shift on a Hilbert sum of real planes.
I could take $u,v$ to be the two unit coordinate vectors of the
first plane. Every vector in that plane had a bounded subsequence
of iterates. But I had no right to insist that the vector I was
looking for lie in that plane. A vector supported on two blocks
escaped.

Sometimes in November 2026, I had an example in which every real vector
was recurrent, that is, came back arbitrarily close to itself at
arbitrarily large times, while a complexified orbit escaped. The
powers grew too slowly to settle the question of the exponent.
For a comparison with Aug\'e's rotations see
\cite[Section~2]{GL}.

I had been mapping one plane into a sum of rotating planes.
I reversed the direction of the coupling. I let
infinitely many rotating planes contribute to one real coordinate.
This gave $\norm{S^n}\ge n/\log(n+1)$ with every real vector
recurrent. Could I dispense with the logarithm? In my work on the weighted shifts and the proof of
recurrence, I obtained a second example with $\norm{S^n}/n\to1$
\cite[Theorem~1 and Section~7]{GL}. Again every real vector
was recurrent. Since $\sum_n\norm{S^n}^{-s}<\infty$ for every
$s>1$, the real exponent is one.

What had I used of the hypothesis of M\"uller's Theorem~3.7?
I was able to distinguish the two questions.
For sharpness in the escape question, I needed large power norms
and no orbit tending to infinity. M\"uller's hypothesis required
the orbit of each nonzero vector to be dense. The shift of
M\"uller and Vr\v{s}ovsk\'y sent its first basis vector to zero.

In December 2026, in the direct proof of Problem~4.8 \cite[Sections~4--5 and~7]{G}
I had no need of the passage from polynomials to powers in
Badea, Calderaro, Noor and Viana Reis \cite[Section~4]{B}.
I had separated two copies by real polynomials and averaged over
copies. Real linear combinations of the iterates of $x\ne0$
sufficed to approximate any given vector. The orbit itself was
bounded. Here a single iterate had to do.

For the operator $T$ on $\ell^2$ in \cite[Theorem~A]{B}
every nonzero orbit is dense. For each polynomial $q$ a single sequence of powers
converges strongly to $q(T)$, with norms tending to
$\max(1,\norm{q(T)})$. Take $q=0$. The norms along this sequence
tend to one. In fact, by uniform boundedness, \eqref{growth}
prevent strong convergence of any strictly increasing sequence
of powers on the whole space.

Could I leave the choice of the power until I knew $x$?
In the first proof, worked out with ChatGPT (Astra), I
used an arithmetic progression of times $k_h$. All these powers
approximated $q(T)$ on a prescribed finite-dimensional space.
On the remainder I could estimate the arithmetic mean of the
$p$th powers of the norms.

For $p=1$ and $p=2$ this gave $\norm{T^n}_\mu\ge(n+1)^a$ for any
fixed $0<a<1/p$. Given $s>p$, I could choose $1/s<a<1/p$.
Could I choose the operator before I was given $s$?
Astra suggested changing the weights of the shifts and giving
the $h$th time weight proportional to $1/h$. This gave one
operator for all $s>p$. At this point, I felt the need to consider $1<p<2$. For the converse
in this range the proof again uses the complex Hilbert space
theorem of M\"uller and Vr\v{s}ovsk\'y, this time by means of a
single multiplication operator from $L^2(0,1)$ to $L^p(0,1)$,
as in Theorem~\ref{lpescape}.

For the real operator with $\norm{S^n}/n\to1$, the vectors $u$
and $v$ return separately. The sum of
squares above shows that they cannot return together. Here,
taking $q=1$ in \eqref{choice}, I can bring any prescribed finite number of vectors back together at arbitrarily
large times. I still cannot choose one sequence for the whole space.
\par
I began working on Mostafa Mbekhta's questions in 2018.
Much of what I learnt in trying to answer those questions
proved useful in the present investigation. I am grateful
to the authors of the preprints (related to the invariant subspace problem) that appeared in December
2026, and particularly to Badea, Calderaro, Noor and
Viana Reis~\cite{B}.
\par

\subsection*{The estimate on the remainder}
Write $x=u+v$, where $u$ belongs to a finite-dimensional
subspace on which $T^{k_h}$ approximates $q(T)$ for every
$1\le h\le R$. How small must we take $\norm v$? Suppose that
\[
       \sum_{h=1}^R\pi_h\norm{T^{k_h}v}^p\le K_q^p\norm v^p,
       \qquad \pi_h>0,\quad \sum_{h=1}^R\pi_h=1 ,
\]
with $K_q$ independent of the subspace and of the list of times.
For some $h$ we have $\norm{T^{k_h}v}\le K_q\norm v$, since the
minimum is at most the weighted mean. At this same time
\[
 \norm{(T^{k_h}-q(T))x}
 \le \norm{(T^{k_h}-q(T))u}+(K_q+\norm{q(T)})\norm v .
\]
Thus we may first choose $u$ close to $x$ and then improve the
approximation on $u$ without having to decrease $\norm v$.

For a while we shall have more than we asked for. At the stage
at which the list is chosen we shall bound each of the indicated
powers by a constant depending only on $q$. If we could keep
that bound on the whole space as the least time tends to infinity,
we would contradict \eqref{growth}. What we must keep on the old
space is the approximation at \emph{every} time on the list.
On the added vectors we need only the estimate for the mean.
Section~\ref{means} shows how weighted shifts can supply the
growth and still meet this last requirement.

\subsection*{Why two separations and two approximations?}
We first want the vectors $q(T)x$, $q\in\C[z]$, to be dense
for every $x\ne0$. To test this we must reach a vector on which
a prescribed nonzero functional does not vanish. The finite
construction in Section~\ref{sep} puts two copies of the old
space in a larger one. We call this a separation because a
single polynomial can approximate two independently chosen
polynomial actions on the copies, for the tests defined in
Section~\ref{chains}. This is Lemma~\ref{split}(1).

Suppose a vector and a functional on the larger space have norms
at most two. Suppose also that the vector's projection onto the
first copy and the functional's restriction to the second both
have norm at least $1/4$. For each such pair Lemma~\ref{split}(2)
supplies a polynomial, with a common positive lower bound for
the real part of the pairing. This bound depends on the space
just constructed. Asking for greater accuracy in this construction
could change the very bound we wish to preserve. We keep the
space fixed and separate a fresh pair of copies of it. Now we
can make both the error and a weighted sum of the absolute
values of the polynomial coefficients small compared with the
known bound. The latter sum controls the polynomial on the
shifts still to be added.

Once we have a polynomial, how do we replace it by a power?
Starting with a finite chain as in Section~\ref{chains}, with
operator $t$, we first construct $S$ so that $S^c$ approximates $q(t)$ on the inserted copy of the
input space. We fix $c$ and the entire output of this step.
Then we construct $U$ so that $U^L$ approximates the identity
on a copy of the whole space of $S$. If the second approximation can be
repeated $R$ times, we have the list $c+hL$, $1\le h\le R$.
We must pay for the accuracy of these repetitions in the length
$L$. Section~\ref{conv} shows how to keep this length small
enough for the mean estimate. Finally, we append a growing
number of copies of a weighted shift. Once their number exceeds
a given codimension, a span of one suitable vector per copy meets
every subspace of that codimension nontrivially.

The finite arrays and the separation of two copies in
Sections~\ref{chains} and~\ref{sep} follow
\cite[Sections~2--3]{B}. The signed splitting already occurs
in the construction of Claude (Anthropic)
\cite[Lemma~3.2(c)]{Anthropic}. We give the estimates in the
$\ell^p$ norm and modify the gap scales of
\cite[Proposition~4.1]{B} in Section~\ref{conv}.
Section~\ref{tower} puts the five operations together.

For the passage from polynomials to powers one can go from
Section~\ref{means} to Section~\ref{final}, taking
Lemma~\ref{many}, the limit estimates of Section~\ref{tower}
and cyclicity from Section~\ref{cyc} as given.
Section~\ref{consequences} examines the restriction norms of
polynomials, the growth along a subsequence, the spectrum and
the adjoint. For notation, see \hyperref[notation]{page~\pageref*{notation}}.

Read \cite{Read} constructed an operator on $\ell^1$ for which
every nonzero orbit is dense. At $p=1$ our example acts on
$L^1(0,1)$. Can one obtain \eqref{growth} on $\ell^1$ itself?

Mathur and Gupta \cite[Sections~5--8]{MG} use duality and dyadic
subdivision for quasinilpotent operators on reflexive $L^p$
spaces. The dyadic realization in Section~\ref{tower} also works
at $p=1$. In Section~\ref{cyc} we need only restrict functionals
to finite-dimensional spaces.

\section{How to weight the return times}\label{means}

Fix $p$ and $\Phi$ as in Theorem~\ref{main}. \phantomsection\label{sym:times}If the power at time
$c$ approximates a polynomial and the power at time $L$ approximates
the identity, iterating the second approximation suggests the times
\[
                k_h=c+hL,\qquad 1\le h\le R ,
\]
where $c,L,R$ are positive integers and $c\le L$.
For\phantomsection\label{sym:mean} probabilities $\pi_h$ on this list put
\[
 \mathcal M(A)=\sup_{\norm x\le1}
         \left(\sum_{h=1}^R\pi_h\norm{A^{k_h}x}^p\right)^{1/p}.
\]
Here $A$ is a bounded operator and the times and probabilities
are implicit in $\mathcal M$.
How should we choose the probabilities? Keeping just the term at
time $k_h$ gives, for any $T$ satisfying \eqref{growth},
\begin{equation}\label{obstruction}
  \mathcal M(T)^p\ge\pi_h\norm{T^{k_h}}^p
     \ge\pi_h\,\frac{c+hL+1}{\Phi(c+hL+1)} .
\end{equation}
The numerator lies between $hL$ and $3hL$. For a slowly
increasing $\Phi$ we can count on little help from the denominator.
How small can we make the largest of the numbers $h\pi_h$?
If~their maximum is $B$, then
\[
              1=\sum_{h=1}^R\pi_h\le B\sum_{h=1}^R\frac1h .
\]
Equality requires $\pi_h=B/h$ for every $h$. Thus the unique
minimizing choice is given by\phantomsection\label{sym:harmonic}
\[
 H_0=0,\qquad H_R=\sum_{h=1}^R\frac1h,\qquad
                  \pi_h=\frac1{hH_R}.
\]

What if we retain the denominator? Put $a_h=(k_h+1)/\Phi(k_h+1)$.
For $B=\max_h a_h\pi_h$ we now have $1\le B\sum_h a_h^{-1}$,
with equality precisely when all $a_h\pi_h$ are equal. Hence
\[
 \min_{\pi}\max_h a_h\pi_h=\frac1{\sum_i a_i^{-1}},\qquad
 \pi_h=\frac{a_h^{-1}}{\sum_i a_i^{-1}}\quad\text{at the minimum}.
\]
In particular, \emph{whatever} probabilities we choose,
\begin{equation*}
 1\le\mathcal M(T)^p\sum_{h=1}^R a_h^{-1}
 \le\mathcal M(T)^p\,\frac{H_R(1+\log(3RL))}{L}
 \tag{\ref*{obstruction}a}\label{spacing}
\end{equation*}
by \eqref{obstruction}, since $hL\le k_h+1\le3RL$.
This will rule out one choice of spacing in Section~\ref{conv}.

Both minimizations concern a single term at a time. A vector
on which the last term is large may also contribute to all
the earlier terms. We shall see this even in four dimensions.
Our object is a bound for the whole sum, independent of the
number of terms and of the block on which the times were chosen.

\subsection*{The shifts that produce the lower bound}
The shift of \cite[Example~4]{MV} suggests prescribing the norm
with which the $i$th unit vector reaches the zeroth coordinate.
Put\phantomsection\label{sym:product}
\[
              w_i=\left(\frac{i+1}{\Phi(i+1)}\right)^{1/p}
                     \qquad(i\ge0).
\]
Then $w_0=1$ and $w_i\ge1$ since $1+\log n\le n$.
Dividing two successive products of weights gives the required
shift. \phantomsection\label{sym:shift}On $\ell^p(\{0,\ldots,N\})$ with unit vectors $f_i$ set
\[
 B_N f_0=0,\qquad B_N f_i=\frac{w_i}{w_{i-1}}f_{i-1}
                             \quad(1\le i\le N).
\]
Thus
\begin{equation}\label{Bpower}
 B_N^kf_i=\frac{w_i}{w_{i-k}}f_{i-k}\quad(i\ge k),\qquad
 B_N^kf_i=0\quad(i<k).
\end{equation}
We know the image $B_N^kf_k=w_k f_0$ for $k\le N$. We do not
need to know which column attains the norm. Monotonicity of $\Phi$
gives
\begin{equation}\label{ratio}
 \frac{w_i^p}{w_{i-k}^p}
 =\frac{i+1}{i-k+1}\,\frac{\Phi(i-k+1)}{\Phi(i+1)}
 \le 1+\frac{k}{i-k+1}\le k+1 \qquad(i\ge k).
\end{equation}
Distinct surviving columns have distinct destinations. Hence
$\norm{B_N^k}\le(k+1)^{1/p}$ for all $k\ge0$, whether or not
the sequence $(w_i)$ is increasing.

For example, take $N=3$, $c=L=1$, $R=2$ and
$\Phi(n)=1+\max\{0,\log(n/4)\}$. Thus $w_i^p=i+1$ for
$0\le i\le3$. Put $\pi_1=t$ and $\pi_2=1-t$, with
$0\le t\le1$. By \eqref{Bpower},
\[
 t\norm{B_3^2x}^p+(1-t)\norm{B_3^3x}^p
       =3t|x_2|^p+\big(2t+4(1-t)\big)|x_3|^p .
\]
The supremum for $\norm x\le1$ is $\max(3t,4-2t)$, attained
on one of the last two unit vectors. The first expression
increases and the second decreases, so the minimum occurs at
$3t=4-2t$, or $t=4/5$. Balancing $h\pi_h$ gives $t=2(1-t)$,
or $t=2/3$, and balancing
$a_h\pi_h$ gives $3t=4(1-t)$, or $t=4/7$. The extra $2t$
comes from the image of $f_3$ at time two.

For the infinite shift with weights $((i+1)/i)^a$, $i\ge1$,
$0<a<1/p$, Berm\'udez, Bonilla, M\"uller and Peris bound the mean
of consecutive $p$th powers of the orbit norms in the proof of
\cite[Theorem~2.1]{BBMP}. Keeping just our $R$ terms from a
sum of $c+RL$ nonnegative terms and dividing by $R$ would cost a
factor $(c+RL)/R$ for the unweighted mean. Here the spacing itself
can grow. Moreover, the products $w_i$ in our construction satisfy
$w_i/(i+1)^a\to\infty$ for every fixed $a<1/p$, since
$\Phi(i+1)\le1+\log(i+1)$.

We return to the harmonic probabilities. On the column $f_{k_t}$
with $k_t\le N$, the last surviving term in the mean is
\[
       \frac{w_{k_t}^p}{tH_R}
       \le\frac{3L}{H_R\Phi(L+1)} .
\]
For an arbitrary column $f_i$ the last surviving iterate need
not reach $f_0$. Allowing $i$ to run up to $2k_t-1$ will replace
the factor three by four. Earlier iterates have at least one
whole spacing left to travel.

\Needspace{8\baselineskip}
\begin{lemma}\label{packet}
If $1\le c\le L$ and
\[
                  \frac{4L}{H_R\Phi(L+1)}\le1 ,
\]
then $\mathcal M(B_N)^p\le4$ for every $N$, with
$\pi_h=1/(hH_R)$.
\end{lemma}
\begin{proof}
For fixed $h$ the surviving coordinates do not overlap. Expanding
the norm of $B_N^{k_h}x$ and interchanging the finite sums gives
\[
 \sum_{h=1}^R\pi_h\norm{B_N^{k_h}x}^p
 =\sum_{i=0}^N |x_i|^p
       \sum_{h:k_h\le i}\frac{1}{hH_R}\frac{w_i^p}{w_{i-k_h}^p}.
\]
It suffices to bound each inner sum. Fix $i$ for which it is
nonempty and let $t$ be the largest index with $k_t\le i$.
Write $D_h=w_i^p/w_{i-k_h}^p$ for $h\le t$. If $i\ge2k_t$,
then $D_h\le2$ by \eqref{ratio}, so the sum is at most two.

Suppose $i<2k_t$. For $h<t$ we have $i-k_h\ge(t-h)L$ and
$k_h\le(h+1)L$. Consequently
\[
 D_h\le1+\frac{h+1}{t-h},\qquad
 \sum_{h<t}\frac{D_h}{hH_R}
 \le\frac1{H_R}\sum_{h=1}^{t-1}
       \left(\frac1h+\frac2{t-h}\right)
 =\frac{3H_{t-1}}{H_R}\le3 .
\]
At $h=t$ the denominator $i-k_t+1$ in \eqref{ratio} can equal
one. We use instead $w_{i-k_t}\ge1$ and
$L+1\le i+1\le2k_t\le4tL$ to obtain
\[
       \frac{D_t}{tH_R}
       \le\frac{i+1}{tH_R\Phi(i+1)}
       \le\frac{4L}{H_R\Phi(L+1)}\le1 .
\]
This also covers $t=1$, when the preceding sum is empty.
\end{proof}

\smallskip
\noindent\emph{Could we have given equal weight to the times $k_h$?}
Keep $\Phi$ fixed as in Theorem~\ref{main}. For each list, the
unit vector $f_{k_R}$ gives an arithmetic mean of the $p$th powers
tending to infinity as $R\to\infty$, uniformly over all positive
integers $c,L,N$ with $c\le L$ and $N\ge k_R$.
Indeed, put $m=\lfloor\sqrt R\rfloor$ for $R\ge4$. By
\eqref{Bpower}, writing $j=R-h+1$, we get
\[
\begin{aligned}
 \frac1R\sum_{h=1}^R\norm{B_N^{k_h}f_{k_R}}^p
 &=\frac{k_R+1}{R\Phi(k_R+1)}
   \sum_{j=1}^R\frac{\Phi(1+(j-1)L)}{1+(j-1)L}\\
 &\ge\frac{L+\Phi(m)(H_R-H_{m-1})}{1+\log(3RL)} .
\end{aligned}
\]
In fact $RL\le k_R+1\le3RL$. The term $j=1$ contributes
$1$ to the sum since $\Phi(1)=1$. For $j\ge m\ge2$ we have
$j\le1+(j-1)L\le jL$, so each such term is at least
$\Phi(m)/(jL)$. This gives the inequality.
If $L\le R$, use
$H_R-H_{m-1}\ge\int_m^{R+1}dt/t\ge\tfrac12\log R$
to obtain the lower bound
$\Phi(m)\log R/(2(1+\log(3R^2)))$, which tends to infinity.
If $L>R$, the first term alone gives at least
$L/(1+\log(3L^2))$, which tends to infinity with $L$.

We shall add many copies of these shifts. The following identity
explains why their number does not affect the estimate. On a finite
$\ell^p$ direct sum, for the same times and probabilities,
\begin{equation}\label{maxmean}
      \mathcal M\left(\bigoplus_i A_i\right)=\max_i\mathcal M(A_i).
\end{equation}
Indeed for $x=(x_i)$ the mean of the $p$th powers is the sum of
the corresponding means on $x_i$. It is at most
$\max_i\mathcal M(A_i)^p\sum_i\norm{x_i}^p$. Testing on one
summand gives the reverse inequality.

\subsection*{Which bound can survive an enlargement?}
For the same list we have
\[
 \mathcal M(A)^p
 =\sup_{\norm x\le1}\sum_h\pi_h\norm{A^{k_h}x}^p
 \le\sum_h\pi_h\sup_{\norm x\le1}\norm{A^{k_h}x}^p .
\]
For $A=T$ satisfying \eqref{growth}, the right side tends to
infinity as the least time tends to infinity, since it is at
least $\min_h\{(k_h+1)/(1+\log(k_h+1))\}$.
On $B_N$ with $N\ge k_R$ the unit vector $f_{k_h}$ which gives the lower
bound at time $k_h$ changes with $h$. For the harmonic probabilities
and under its spacing hypothesis, Lemma~\ref{packet} bounds
the left side for $B_N$. There we must keep the same vector
throughout the sum.

How accurately must we preserve \eqref{maxmean} when we join
the summands? The number $\mathcal M(A)$ is the norm of the map
$x\mapsto(\pi_h^{1/p}A^{k_h}x)_h$ into the $\ell^p$ sum of
$R$ copies of the space. If $\norm{S^{k_h}-D^{k_h}}\le\eta$
for every $h$, the difference of these maps has norm at most
$\eta(\sum_h\pi_h)^{1/p}=\eta$. Consequently
\[
                     \mathcal M(S)\le\mathcal M(D)+\eta .
\]
We can therefore allow a summable sequence of errors, provided
each subsequent comparison covers all the powers on our list.

\section{Finite chains and short powers}\label{chains}

A direct sum would preserve the estimates of Section~\ref{means}
but would also preserve each summand. We need to join the summands
without losing the estimates already obtained for a finite list
of powers. For this purpose we use a finite nilpotent operator
with a single chain. Its last vector can be joined to the next
chain by an arbitrarily small nonzero multiple of the next
generator.

A\phantomsection\label{sym:block} \emph{block} is a triple $(K,t,e)$ where $K$ is a finite-dimensional
coordinate $\ell^p$ space of dimension $d\ge3$, $t\in\cB(K)$, $e\in K$, $t^d=0$ and
$e,te,\ldots,t^{d-1}e$ is a basis. The vector $e$ is the generator
of the chain and has norm one. All finite direct sums below have the $\ell^p$ norm. \phantomsection\label{sym:copy}A coordinate copy of
$K$ has insertion $J$ and coordinate projection $Q$ onto $K$,
so $QJ=I$. The two maps have norm one. When we enlarge a block,
the embedding of its space need not send its generator to the
generator of the new chain.

\Needspace{10\baselineskip}
At a later stage we shall prescribe the action of a polynomial
on two copies separately. Even a polynomial with small norm on
the old block can be large on a newly added shift. By
\eqref{ratio}, \phantomsection\label{sym:coeff}for $g(z)=\sum g_kz^k$ we have
\[
    \norm{g(B_N)}\le\sum_{k\ge0}(k+1)^{1/p}|g_k|=:|g|_{1/p} .
\]
Write $|g|_0=\sum_k|g_k|$. \phantomsection\label{sym:tests}We call the elements of
\[
 \cT(t)=\{g\in z^2\C[z]:\deg g<d,\quad |g|_{1/p}\le1,\quad
                               \norm{g(t)}\le1\}
\]
\emph{tests} on the block. The zero polynomial is included, with
degree $-\infty$. Since $t^d=0$, discarding terms of degree
at least $d$ leaves $g(t)$ unchanged and cannot increase either
coefficient norm. The degree restriction will let us compare
$g(t)$ with the action on its copy at the next step. The reason
for the factor $z^2$ will appear in Section~\ref{sep}.

In\phantomsection\label{sym:enlarge} each enlargement a new operator $S$ is compared to a direct sum
$D$ of one or two copies of $t$ and additional shifts. For a
prescribed $0<\eta\le1$ we require
\begin{equation}\label{low}
             \norm{S^k-D^k}\le\eta\qquad(0\le k\le d).
\end{equation}
We call these the \emph{short powers} at this step.
\Needspace{16\baselineskip}
On the new coordinates we sometimes need a long string of
forward steps to amplify a small coefficient. How large a
constant positive weight can we afford if the first $d$ power
norms must be at most two? On a string with at least $d$ steps
the $d$th power alone requires the weight to be at most
\phantomsection\label{sym:short}$\rho=2^{1/d}$. Conversely
$\rho^k\le2$ for $k\le d$, while $\rho^i\to\infty$ as
$i\to\infty$ for fixed $d$. Thus we use truncated forward
shifts of weight $1$ or $\rho$. For the backward shifts $B_N$
we have instead $\norm{B_N^k}\le(k+1)^{1/p}$ by \eqref{ratio}.

In particular all added shifts have norm at most two. Put
$M_t=\max(2,\norm t)$, so $\norm D\le M_t$. If
$\norm{S-D}\le1$, then $\norm S\le M_t+1$ and for $1\le k\le d$
\[
 S^k-D^k=\sum_{i=0}^{k-1}S^{k-1-i}(S-D)D^i,\qquad
 \norm{S^k-D^k}\le k(M_t+1)^{k-1}\norm{S-D}.
\]
For \eqref{low} it therefore suffices to take
\[
 \norm{S-D}\le\delta_d(\eta):=\frac{\eta}{d(M_t+1)^d}.
\]
The $k=0$ difference vanishes. For $\deg g\le d$ we obtain
\begin{align}
 \norm{g(S)-g(D)}&\le\eta |g|_0,\label{lowpoly}\\
 \norm{g(S)}&\le\max\{\norm{g(t)},2|g|_{1/p}\}+\eta |g|_0.
 \label{globalstep}
\end{align}
For the ordinary shifts we used $\rho^k\le2$ up to degree $d$.

\subsection*{The two bases}
We use the arrays of \cite[Section~2]{B}. The coordinate basis
determines the norm. In a different basis the operator is a
single truncated shift. \phantomsection\label{sym:bases}To keep the two roles distinct, write $h_{r,i}$ for
a chain vector and $\phi_{r,i}$ for a new unit coordinate vector.
Arrange\phantomsection\label{sym:row} the chain vectors in successive rows of equal length
$P$, with $0\le i<P$ and rows numbered from zero. The operator $S$
takes each chain vector to the next in row order and kills the last
one. In formulas for $S^P$ take a row beyond the array to be zero.
Thus $S^Ph_{r,i}=h_{r+1,i}$. The initial segment of a row will be
called its \emph{head} and the remaining segment its \emph{gap}.
We use the same names for the associated coordinate subspaces. The chain
vectors in a gap are scalar multiples of the unit coordinate vectors
$\phi_{r,i}$. A head either carries a copy of the old basis or
uses earlier rows plus a nonzero multiple of its own new coordinate.
We call these two kinds of heads \emph{copy heads} and
\emph{recursion heads}, respectively. The change of basis is
triangular by rows, with invertible diagonal blocks.

Where can a single step of the chain differ from a coordinate
shift on a recursion head? In both arrays the recursion has
the form
\[
 \theta_r\phi_{r,i}=h_{r,i}-\sum_j a_j h_{r-1,i+j}
\]
with the same $\theta_r\ne0$ and coefficients throughout that head.
If $i+1$ is still in the head and the indicated columns of the
preceding row can advance one place within that row, then
\[
 \theta_r S\phi_{r,i}=h_{r,i+1}-\sum_j a_j h_{r-1,i+j+1}
                  =\theta_r\phi_{r,i+1}.
\]
The cancellation stops at the end of the head. There we must
compare the gap entries of two rows.

\Needspace{32\baselineskip}
Figure~\ref{arrays} compares the two arrays we shall use.
In a separation each successive head within a group loses one
column. In a conversion the heads keep their length, and a new
head may use part of the preceding gap.

\begin{figure}[!htb]
\centering
\begin{tikzpicture}[x=10.8mm,y=5.6mm,font=\footnotesize,
  movearrow/.style={-{Stealth[length=4pt,width=3.3pt]},line width=.6pt},
  edge/.style={draw=black!70,line width=.32pt}]
\newcommand{\columnsfor}[1]{
  \node at (-1,1) {$r\backslash i$};
  \foreach \col in {0,...,4} \node at (\col,1) {$\col$};
  \node at (5,1) {$\cdots$};
  \node at (6,1) {$#1-1$};
}
\newcommand{\chainrow}[3]{
  \node at (-1,-#1) {$#1$};
  \fill[black!#3] (-.5,-#1-.5) rectangle (#2-.5,-#1+.5);
  \foreach \col in {0,...,4,6}
    \draw[edge] (\col-.5,-#1-.5) rectangle (\col+.5,-#1+.5);
  \node at (5,-#1) {$\cdots$};
}
\newcommand{\copylabels}[1]{
  \node at (0,-#1) {$e$};
  \node at (1,-#1) {$te$};
  \node at (2,-#1) {$t^2e$};
}
\node[anchor=west] at (-1.5,2.15)
  {\textit{(a) Separation} \quad $d=3$};
\columnsfor{P}
\chainrow{0}{3}{34}
\chainrow{1}{2}{12}
\chainrow{2}{1}{12}
\chainrow{3}{3}{34}
\chainrow{4}{2}{12}
\chainrow{5}{1}{12}
\copylabels{0}
\copylabels{3}
\draw[line width=.8pt] (-.5,-2.5)--(6.5,-2.5);
\draw[movearrow] (2.95,-1)--(3.89,-1);
\node at (4.19,-1) {$S$};
\draw[movearrow] (3.83,-3)--(3.83,-4);
\node[fill=white,inner sep=1pt] at (4.19,-3.5) {$S^P$};
\draw[decorate,decoration={brace,amplitude=3pt}] (6.7,.45)--(6.7,-2.45);
\draw[decorate,decoration={brace,amplitude=3pt}] (6.7,-2.55)--(6.7,-5.45);
\node at (8.68,1) {$u=\lambda^{-2}$};
\node at (8.68,-.55) {$c_-=-\lambda$};
\node at (8.68,-1.45) {$(s_-,\Gamma_-,\gamma_-)=(1,u,u^2)$};
\node at (8.68,-3.55) {$c_+=\lambda$};
\node at (8.68,-4.45) {$(s_+,\Gamma_+,\gamma_+)=(u^3,u^4,u^5)$};
\begin{scope}[shift={(0,-8.9)}]
\node[anchor=west] at (-1.5,2.15)
  {\textit{(b) Conversion} \quad $d=3$, $\ell=1$, $d'=4$, $m=4$};
\columnsfor{c}
\chainrow{0}{3}{34}
\foreach \row in {1,...,4} {\chainrow{\row}{3}{12}}
\copylabels{0}
\draw[dash pattern=on 2pt off 1.5pt,line width=.7pt]
  (2.56,.39) rectangle (3.44,-2.39);
\draw[movearrow] (3.83,-1)--(3.83,-2);
\node[fill=white,inner sep=1pt] at (4.19,-1.5) {$S^c$};
\draw[movearrow] (2.95,-4)--(3.89,-4);
\node at (4.19,-4) {$S$};
\node at (7.8,1) {$b_r$};
\node at (9.5,1) {$G_r$};
\draw[edge] (7.22,.53)--(10.13,.53);
\foreach \row/\taper/\scalevalue in
  {0/{\text{--}}/{\Gamma},1/1/{\Gamma},2/{2/3}/{\Gamma\vartheta},
   3/{1/3}/{\Gamma\vartheta^2},4/0/{\Gamma\vartheta^3}}{
 \node at (7.8,-\row) {$\taper$};
 \node at (9.5,-\row) {$\scalevalue$};
}
\end{scope}
\end{tikzpicture}
\caption{The arrows show the action on the chain vectors $h_{r,i}$. The dark
cells carry the indicated vectors under $s_\sigma J_\sigma$ in
(a) and $J$ in (b). The light cells form the other heads. White
cells belong to gaps. Some gap columns are omitted. The dashed frame marks the gap entries that can
contribute to the next head in (b). The scales are given in
Sections~\ref{sep} and~\ref{conv}.}
\label{arrays}
\end{figure}

\section{Two copies and independent polynomials}\label{sep}

We adapt the separation in \cite[Proposition~3.1]{B}. We want
one polynomial in the new operator to act as two independently
prescribed polynomials in $t$. The direct sum $t\oplus t$
alone cannot distinguish the copies. Suppose that a long power,
after rescaling, could give opposite signs on them. Squaring
would erase the signs, whereas multiplication by the direct sum
would retain them. \phantomsection\label{sym:two}With $J_\pm,Q_\pm$ the two insertions and
projections, put
\[
 Z=J_+tQ_+-J_-tQ_-,\qquad D_\pm=J_\pm t^2 Q_\pm .
\]
If $D$ acts as $t$ on each copy and preserves the coordinate
complement, then
\[
           Z^2=D_++D_-,\qquad DZ=D_+-D_- .
\]
Taking the half-sum and half-difference recovers $t^2$ separately on
each copy. We shall approximate $Z$ by a rescaled power.
This accounts for the factor $z^2$ in the tests. The degree of
the separating polynomial also matters, since the weight in
$|g|_{1/p}$ increases with the degree.

How can we ensure that the vector has a component in the first
copy and the functional sees the second? Put
$V=2^{-1/p}(J_-+J_+)$. For any unit vectors $u,w$ in the old
space and any unit functional $f$ on the new one we have
\[
 \norm{Q_-Vu}=2^{-1/p},\qquad
 \norm{fJ_+}\ge 2^{1/p}\Re f(Vw)-1,
\]
since $\Re f(J_-w)\le1$. As $2^{1/p}\ge\sqrt2$, near attainment
at $Vw$ leaves room for small errors in both the vector and the
functional. Section~\ref{cyc} will use the margins in part~(2)
below.

\Needspace{15\baselineskip}
\begin{lemma}\label{split}
Given a block, $0<\eta\le1$ and $0<\xi\le1$, there is a block
$(E,S,J_-e)$ containing two coordinate copies $J_-K,J_+K$.
Its comparison $D$ has those two copies of $t$ and ordinary shifts
as in Section~\ref{chains}, and \eqref{low} holds. The embedding is
$V=2^{-1/p}(J_-+J_+)$. The following two properties hold.
\begin{enumerate}
\item For every $g_\pm\in\cT(t)$ there is $g\in\cT(S)$ with
\begin{equation}\label{splitgoal}
 |g|_{1/p}\le\xi,\qquad
 \left\|g(S)-\sum_{\sigma=\pm}J_\sigma g_\sigma(t)Q_\sigma\right\|
 \le\xi.
\end{equation}
\item There is $\mu>0$ depending on this new block such that, whenever
$v\in E$, $y\in E^*$ satisfy
\[
  \norm v,\norm y\le2,\qquad
  \norm{Q_-v}\ge1/4,\qquad \norm{yJ_+}\ge1/4,
\]
some $g\in\cT(S)$ satisfies $\Re y(g(S)v)\ge\mu$.
\end{enumerate}
\end{lemma}

\begin{proof}
Use $2d$ rows of length $P$ in two groups starting at $r_-=0$
and $r_+=d$. The first $d$ cells of the first row of each group
carry one copy of $K$. For every other cell take one new scalar
coordinate. Their $\ell^p$ sum with the two copies is $E$, of
dimension $2dP$. If we
want the row power $S^P$ to act approximately as $c_\sigma t$
there, the next row must begin with $c_\sigma$ times the preceding
head shifted by one column. The term in the new coordinate makes
the resulting vectors independent. We repeat this rule, shortening
the head by one at each step.

We use the scales of \cite[Proposition~3.1, Step~1, (3.1)]{B}.
Choose $\lambda\ge2$ and put $c_-=-\lambda$, $c_+=\lambda$.
Write $s,\Gamma,\gamma$ for the scales of the copy, the new
head coordinates and the gaps in one group. The two ratios
$\Gamma/s$ and $\gamma/\Gamma$ measure the error on the copy
and the contribution of a gap at a head boundary. We make both
equal to $u=\lambda^{-2}$, so that even $\lambda u\to0$.
With $s_-=1$ this gives $\Gamma_-=u$ and $\gamma_-=u^2$.

At the change of group the row power can carry a head coordinate
into the second copy with coefficient $s_+/\Gamma_-$ and a gap
coordinate into it with coefficient $s_+/(\gamma_-\rho^i)$.
To bound both coefficients by $u$ using only $\rho^i\ge1$,
it suffices to have
\[
                  s_+\le u\Gamma_-=u^2,\qquad
                  s_+\le u\gamma_-=u^3 .
\]
Taking the smaller upper bound gives
\[
 \begin{array}{c|cccc}
 \sigma&s&\Gamma&\gamma&c_\sigma\\ \hline
 -&1&u&u^2&-\lambda\\
 +&u^3&u^4&u^5&\lambda
 \end{array}
\]
In group $\sigma$ we suppress the subscripts on $s,\Gamma,\gamma$
and write $r=r_\sigma+j$, $0\le j<d$. For $P\ge d+2$ define
\[
 h_{r,i}=
 \begin{cases}
  sJ_\sigma t^i e,&j=0,\ i<d,\\
  c_\sigma h_{r-1,i+1}+\Gamma\phi_{r,i},&j>0,\ i+j<d,\\
  \gamma\rho^i\phi_{r,i},&i+j\ge d.
 \end{cases}
\]
The spaces of the two copy heads carry their original coordinate
norms. On the other heads $D$ is the unit forward shift truncated at
the head end. On the gaps it is the truncated shift of weight $\rho$.

What happens at the end of the head in row one of
Figure~\ref{arrays}(a)? The recursion gives
\[
 h_{1,1}=-\lambda J_-t^2e+u\phi_{1,1}.
\]
Since $D\phi_{1,1}=0$ and $SJ_-t^2e=h_{0,3}$, we have
\[
 (S-D)\phi_{1,1}
 =u^{-1}(h_{1,2}+\lambda h_{0,3})
 =u\rho^2\phi_{1,2}+2\lambda u\phi_{0,3}.
\]
Here $\rho^3=2$. The two coordinates are disjoint, so the norm
is $u(\rho^{2p}+(2\lambda)^p)^{1/p}\le 2(1+\lambda)u$.

\smallskip
\noindent\emph{Choosing the row length.}
The estimates must hold for all pairs of tests on the old block.
Write $\xi_i$ for the coefficient functionals of the chain
$(t^ie)_{0\le i<d}$ and put
\[
  \kappa=\sum_{i<d}\norm{\xi_i},\qquad
  H_t=d+\max_{i<d}\norm{t^ie}.
\]
For $i+j<d$ the recursion gives
\[
 h_{r,i}=s c_\sigma^j J_\sigma t^{i+j}e
      +\Gamma\sum_{\ell=0}^{j-1}c_\sigma^\ell\phi_{r-\ell,i+\ell} .
\]
The sum is empty for $j=0$. In particular
$\norm{h_{r,0}}\le H_t(1+\lambda)^d$. At a gap exit we must divide the next such
vector by $\gamma\rho^{P-1}$. The smaller of the two gap
scales is $u^5$. To leave a factor $u$ we choose the least
$P\ge d+2$ for which
\[
               \rho^{P-1}\ge (1+\lambda)^d u^{-6}.
\]
Taking logarithms gives
$P\le d+2+d^2\log_2(1+\lambda)+12d\log_2\lambda$.
Thus $P=O_d(1+\log\lambda)$. On a copy head $S-D$ kills $J_\sigma t^ie$ for $i<d-1$
and sends $J_\sigma t^{d-1}e$ to a vector of norm $\gamma\rho^d/s$. On a recursion head the difference vanishes
until its last coordinate, whose image is
\[
 \Gamma^{-1}(h_{r,d-j}-c_\sigma h_{r-1,d-j+1}).
\]
Both terms here come from gaps, so its norm is at most
$2(1+\lambda)u$. The last coordinate of each gap goes to
$h_{r+1,0}/(\gamma\rho^{P-1})$, of norm at most $H_tu$,
or zero at the end of the array.

\smallskip
\noindent\emph{The power at a row length.}
We compare $S^P$ with $\lambda Z$. For $i<d-1$ the recursion
on the first new head gives
\[
 S^P J_\sigma t^i e=\frac{h_{r_\sigma+1,i}}s
 =c_\sigma J_\sigma t^{i+1}e+\frac{\Gamma}{s}\phi_{r_\sigma+1,i}.
\]
The error is therefore $u\phi_{r_\sigma+1,i}$. For $i=d-1$ the image is
$(\gamma/s)\rho^{d-1}\phi_{r_\sigma+1,d-1}$, of norm at most
$2u^2$. On a recursion coordinate the image under $S^P$ is
\[
       \Gamma^{-1}(h_{r+1,i}-c_\sigma h_{r,i+1}).
\]
This equals $\phi_{r+1,i}$ if $i+j+1<d$. At equality the second
chain vector lies in a gap. The first lies in a gap of the same
group, equals $u^3J_+e$ at the change of group, or is zero at the
end. In the same group the two gap terms have total norm at
most $2(1+\lambda)u$. At the change of group the first term,
after division by $\Gamma_-$, has norm $u^2$, so the same bound
holds there and at the end.

Gap coordinates shift down one row with coefficient $1$ inside
a group. At the change of group the coefficient is $u^3$ for
$i\ge d$. For $1\le i<d$ the image is
$u\rho^{-i}J_+t^ie$. The gap coordinates in the last row go to
zero. Although $S^P$ kills every \emph{chain vector} in that row,
its one head coordinate satisfies
\[
 S^P\phi_{2d-1,0}
 =-\frac{\lambda}{\Gamma_+}h_{2d-1,1}
 =-\lambda u\rho\,\phi_{2d-1,1}.
\]
Indeed $h_{2d-1,0}=\lambda h_{2d-2,1}+\Gamma_+\phi_{2d-1,0}$.
This is the last of the boundary terms just estimated.

The following table collects the bounds. Each entry bounds the
norm of the operator on all the indicated inputs together. For a copy head we use its coefficient functionals.
The last line includes all gap exits. For one step each such exit
costs at most $H_tu$. For $P$ steps the remaining nonzero images
are coordinate shifts of weight $1$ or $u^3$ with distinct
destinations, so their joint norm is at most one.
\[
\begin{array}{lcc}
\text{Input coordinates} & S-D & S^P-\lambda Z\\ \hline
\text{Two copy heads} &4\kappa u^2&2\kappa u\\
\text{Last coordinate of each other head}
 &4(d-1)(1+\lambda)u&4(d-1)(1+\lambda)u\\
\text{Gaps entering the second copy in }P\text{ steps}
 &0&(d-1)H_tu\\
\text{All remaining coordinates}&2dH_tu&1
\end{array}
\]
In the first line we used $2u^2\le u$ for the error at a row
length. Put
\[
 a_\lambda=(4\kappa+4d+2dH_t)(1+\lambda)u .
\]
It follows that
\begin{equation}\label{rowsep}
  \norm{S-D}\le a_\lambda,\qquad
  \norm{S^P-\lambda Z}\le1+a_\lambda .
\end{equation}

\smallskip
\noindent\emph{Polynomial separation.}
Recall $M_t=\max(2,\norm t)$ and write
$C_d=(M_t+1)^d$, $U_\lambda=dC_d a_\lambda$.
Require $U_\lambda\le\eta$. Then $a_\lambda\le1$,
$\norm S\le M_t+1$ and the short powers in \eqref{low} have error
at most $U_\lambda$. \phantomsection\label{sym:rescale}For $Z_\lambda=S^P/\lambda$ put $E_\lambda=2/\lambda$.
By \eqref{rowsep}, $\norm{Z_\lambda-Z}\le E_\lambda$. Since $\norm Z\le M_t$,
\[
 \begin{aligned}
 \norm{Z_\lambda^2-Z^2}
  &\le (\norm{Z_\lambda}+\norm Z)E_\lambda
   \le(2M_t+E_\lambda)E_\lambda,\\
 \norm{SZ_\lambda-DZ}
  &\le\norm S E_\lambda+\norm{S-D}\norm Z
   \le(M_t+1)E_\lambda+M_t a_\lambda .
 \end{aligned}
\]
Here we expanded the differences as
$Z_\lambda(Z_\lambda-Z)+(Z_\lambda-Z)Z$ and $S(Z_\lambda-Z)+(S-D)Z$.
The error in approximating $D_\pm$ by $(Z_\lambda^2\pm SZ_\lambda)/2$ is
therefore at most
\[
 F_\lambda=\tfrac12\big((2M_t+E_\lambda)E_\lambda
                 +(M_t+1)E_\lambda+M_t a_\lambda\big).
\]
Write $g_\pm=z^2l_\pm$. The factor $z^2$ is the part we have
just separated. The rest can be supplied by short powers,
since $l_\sigma(D)D_\sigma=J_\sigma g_\sigma(t)Q_\sigma$.
Substituting $z^P/\lambda$ for the signed action and $z$ for
the short action in the two half-sums gives
\[
   g_0(z)=\sum_{\sigma=\pm}l_\sigma(z)
       \frac{\lambda^{-2}z^{2P}+\sigma\lambda^{-1}z^{P+1}}2 ,
\]
interpreting the signs as numbers. Since $|l_\sigma|_0\le1$
and $\deg l_\sigma\le d-3$, we have
\[
 \norm{l_\sigma(S)}\le C_d,\qquad
 \norm{l_\sigma(S)-l_\sigma(D)}\le U_\lambda .
\]
In each summand first replace the half-sum or half-difference by
$D_\sigma$, at a cost at most $C_d F_\lambda$. Then replace
$l_\sigma(S)$ by $l_\sigma(D)$, at a cost at most $M_t^2U_\lambda$,
since $\norm{D_\sigma}\le M_t^2$. Adding the two estimates gives
\[
 \norm{g_0(S)-B}\le2(C_d F_\lambda+M_t^2 U_\lambda),\qquad
 B=\sum_{\sigma=\pm}J_\sigma g_\sigma(t)Q_\sigma .
\]
The polynomial $g_0$ is divisible by $z^2$. The sum of the absolute
values of the coefficients of its two summands is at most
$\lambda^{-2}+\lambda^{-1}\le2/\lambda$. Its degree is at most
$2P+d-3<2dP$, so
\[
      |g_0|_{1/p}\le(2P+d)^{1/p}\,2/\lambda\longrightarrow0.
\]
Divide $g_0$ by $\max(1,\norm{g_0(S)})$. Since the desired direct
sum $B$ is a contraction, the change in the operator has norm
$\max(0,\norm{g_0(S)}-1)\le\norm{g_0(S)-B}$. This at most
doubles the approximation error and cannot increase the
coefficient norm.
Thus we may try $\lambda=2,4,8,\ldots$, choosing $P$ as above
at each trial, until
\[
 U_\lambda\le\eta,\qquad
 4(C_d F_\lambda+M_t^2U_\lambda)\le\xi,\qquad
 \frac{2(2P+d)^{1/p}}{\lambda}\le\xi .
\]
All three left sides tend to zero because $a_\lambda\to0$ and
$P=O_d(1+\log\lambda)$. The choice works for every pair of tests.

\smallskip
\noindent\emph{From one copy to the other.}
The second assertion asks for a positive pairing, however small.
We can therefore scale a polynomial after finding its value on $v$.
Which part of the chain can we reach from $v$ with a multiple of
$z^2$?
Index the chain from zero and put $k_0=(d-1)P+1$. The range of
$S^{k_0}$ has zero first-copy projection. Indeed the last head of the
first group consists only of column zero. All subsequent chain
vectors lie in gaps or in the second group, whose recursion starts
afresh on the second copy. Also
$J_+K\subset\ran S^{k_0+1}$ because the second group starts at
$dP\ge k_0+1$. If $Q_-v\ne0$, the first nonzero chain coefficient
of $v$ has index $k<k_0$. Then $v=S^kf(S)J_-e$ with $f(0)\ne0$.
Write $f(S)=f(0)(I+N)$. Since $N$ is a polynomial in $S$
with zero constant term, $N^{2dP}=0$ and
$f(S)^{-1}=f(0)^{-1}\sum_{i=0}^{2dP-1}(-N)^i$.
As $J_-e$ generates the chain, $a(S)J_-e$ runs through $E$
as $a$ runs through $\C[z]$, and so does $f(S)a(S)J_-e$. Hence
\[
        \{g(S)v:g\in z^2\C[z]\}=\ran S^{k+2}\supset J_+K.
\]
For an admissible pair $(v,y)$, choose a unit $w\in K$ with
$y(J_+w)=\norm{yJ_+}>0$, using compactness and a change of
phase. Choose $g$ above with $g(S)v=J_+w$ and let $b$ be its
remainder modulo $z^{2dP}$. Then $b(S)=g(S)$ and dividing $b$
by $\max(1,|b|_{1/p},\norm{b(S)})$ gives a test with strictly
positive real pairing.
For this fixed test the pairing stays above half that value
on a neighborhood of the pair. The admissible pairs form a
closed bounded set in finite dimension. Take a finite subcover
and the least of the corresponding half-values for $\mu$.
\end{proof}

\section{Approximating a polynomial at many times}\label{conv}

We first approximate $q(t)$ on a copy of the old space by one
power $S^c$. To obtain the list $c+hL$ of Section~\ref{means}, we
shall then approximate the identity on the \emph{whole} space
of $S$ in a second enlargement. We call an enlargement
approximating a polynomial by one power a \emph{conversion}.
The accuracy of the second approximation will depend on the number $R$ of repetitions. Its
cost in the length $L$ is therefore part of the assertion we need.

\Needspace{12\baselineskip}
\begin{lemma}\label{convert}
Let $(K,t,e)$ be a block and let $q$ be a polynomial. Take
$0<\eta,\epsilon\le1$ and $\vartheta>\max(1,|q|_0)$.
There is a block $(E,S,Je)$ with one copy $J$ of $K$ and a
comparison $D$ consisting of $t$ and ordinary shifts as in
Section~\ref{chains}. It satisfies \eqref{low}, and there is an
integer $c$ with $d<c<\dim E$ such that
\begin{equation}\label{convgoal}
 \norm{S^cJ-Jq(t)}\le\epsilon,\qquad
 \norm{S^c}\le\max(\norm{q(t)},\vartheta)+\epsilon .
\end{equation}
If $q=1$,
$\epsilon=R^{-2}$ and $\vartheta=1+R^{-2}$, then with the input
block and $\eta$ fixed, we can take
$c=O(1+\log R)$ as $R\to\infty$.
\end{lemma}

\begin{proof}
For the first new row we want the old coordinates of $h_{1,i}$
to be $Jq(t)t^ie$. This suggests combining the columns $i+j$
of row zero with coefficients $\widehat q_j$. To see what the later rows should do, leave the
coefficient of this operation in row $r$ undetermined, say $b_r$.
Number the new rows from $1$ to $m$, with $m\ge2$. The choice $b_1=1$ gives the desired compression. At the last row
we want $b_m=0$ so that the last head consists entirely of new
coordinates. Subtracting the recursions one row apart will leave
the difference $b_{r+1}-b_r$. Since the differences sum to $-1$,
the smallest possible maximum of their absolute values is
$1/(m-1)$. Equal differences attain it. This is the linear taper
of \cite[Proposition~4.1]{B}.

There is a second issue. Suppose the new coordinates in row $r$
have scale $G_r$. After division by $G_r$ the old terms
will contribute at most $|q|_0G_{r-1}/G_r$ times the previous
normalized bound. On the new coordinates the row power will
have a shift term of weight $G_{r+1}/G_r$. Taking the common
ratio $\vartheta$ from row one onwards makes the former multiplier
less than one at every step after the first and keeps the shift
term within the bound in \eqref{convgoal}.

The recursion for the heads is that of \cite[(4.1)]{B}.
The construction there uses a common gap scale.
At the end of a gap the first vector of the next row must be divided by the scale of
the gap we are leaving. With one common gap scale, a bound
proportional to $G_{r+1}$ could be very large. Giving the gap in
row $r$ the factor $G_r$ leaves only $G_{r+1}/G_r$.
The general arrays of \cite[Section~2]{B} allow the scales to vary
from row to row. The particular factor $G_r$ in the gaps will
give us the required bound on the length of a row.

Put\phantomsection\label{sym:taper} $\ell=\max(1,\deg q)$, taking $\ell=1$ for $q=0$, and
$d'=d+\ell$. Take $c>d'$. In rows $0,\ldots,m$ of
length $c$ set
\[
  G_0=\Gamma,\qquad G_r=\Gamma\vartheta^{r-1}\quad(1\le r\le m),
  \qquad b_r=\frac{m-r}{m-1}\quad(1\le r\le m).
\]
Here $0<\Gamma\le1$ and $0<\gamma\le\rho^{-d'}$ will be small.
Write\phantomsection\label{sym:qcoeff} $q(z)=\sum_{j=0}^{\ell}\widehat q_jz^j$, allowing zero coefficients.
Every head has length $d$. Define the chain by
\[
 \begin{aligned}
 h_{0,i}&=Jt^ie &&(i<d),\\
 h_{r,i}&=b_r\sum_{j=0}^{\ell}\widehat q_jh_{r-1,i+j}+G_r\phi_{r,i}
                              &&(r\ge1,\ i<d),\\
 h_{r,i}&=\gamma G_r\rho^i\phi_{r,i}
                              &&(0\le r\le m,\ d\le i<c).
 \end{aligned}
\]
The comparison $D$ has $t$ on the first head and truncated shifts
of weights $1$ on subsequent heads and $\rho$ on all gaps.
The largest index $i+j$ on the right is $d'-1$. Even after one
more step the index is at most $d'<c$.

\Needspace{13\baselineskip}
\smallskip
\noindent\emph{Why does the gap enter the recursion?}
Take $d=3$ and $q(z)=\widehat q_0+\widehat q_1 z$.
In Figure~\ref{arrays}(b) we have taken $m=4$ to illustrate the
recursion. The number of rows needed for a prescribed accuracy
will be chosen below. The entries in the dashed frame occur in
the next heads with coefficients $b_1\widehat q_1,b_2\widehat q_1$
and $b_3\widehat q_1$. There is no fourth contribution since $b_4=0$.

For $i=0,1$ we have $(S^cJ-Jq(t))t^ie=\Gamma\phi_{1,i}$.
For $i=2$ we have $t^3e=0$, but $h_{0,3}$ lies in the gap. Thus
\[
 (S^cJ-Jq(t))t^2e=\widehat q_1h_{0,3}+\Gamma\phi_{1,2}
        =2\widehat q_1\gamma\Gamma\phi_{0,3}+\Gamma\phi_{1,2}.
\]
Write $x=\sum_{i<3}\xi_i(x)t^ie$ for $x\in K$ and put $\kappa=\sum_{i<3}\norm{\xi_i}$.
The triangle inequality gives
\[
 \norm{S^cJ-Jq(t)}
 \le\sum_{i<3}\norm{\xi_i}\norm{(S^cJ-Jq(t))t^ie}
 \le\kappa\Gamma(1+2\gamma|\widehat q_1|).
\]
As $2\gamma\le2\rho^{-4}<1$, this is at most $\kappa\Gamma(1+|q|_0)$.

\smallskip
\noindent\emph{Sizes of the heads.}
For general $d,q,m$ let $A_r$ take the unit basis of $\ell^p_{d'}$ to the first $d'$
chain vectors of row $r$. Let $F$ be the truncated unit forward
shift on $\ell^p_{d'}$ and $\Pi$ the projection there onto
the first $d$ coordinates.
Then
\[
 A_r=b_r A_{r-1}q(F)\Pi+\Delta_r,\qquad
 \norm{\Delta_r}\le G_r\quad(r\ge1).
\]
Indeed each $F^j$ with $0\le j\le\ell$ moves each of the first
$d$ inputs forward $j$ places without truncation. The new columns in
$\Delta_r$ are disjoint and $\gamma\rho^{d'}\le1$. For $U_t:\ell^p_d\to K$ given by $U_t x=\sum_{i<d}x_i t^ie$,
put $C_t=\max(1,\norm{U_t})$. The remaining columns of $A_0$
lie in the gap and form a diagonal contraction on disjoint
coordinates, so $\norm{A_0}\le C_t$ for all the allowed scales. Since $\norm{q(F)}\le \beta:=|q|_0$,
the first quotient $\norm{A_1}/G_1$ is at most $C_t \beta/\Gamma+1$.
At later steps the multiplier of the preceding quotient is at
most $\beta/\vartheta<1$. Thus
\begin{equation}\label{A}
 \frac{\norm{A_r}}{G_r}
 \le\frac{C_t \beta}{\Gamma}\left(\frac \beta\vartheta\right)^{r-1}
       +\sum_{k=0}^{r-1}(\beta/\vartheta)^k
 \le K_0:=\frac{C_t(1+\beta)}{\Gamma}+\frac1{1-\beta/\vartheta}
 \quad(r\ge1).
\end{equation}
For $\beta=0$ the recurrence gives $\norm{A_r}/G_r\le1$ directly.
In particular $K_0$ is independent of $m,c,\gamma$.

\smallskip
\noindent\emph{A whole row.}
Compare $S^c$ with the operator $A$ acting as $Jq(t)Q_0$ on the
first copy, where $Q_0$ is its coordinate projection. On heads
$1,\ldots,m-1$ shift down one row with weight $\vartheta$, and on
the gaps shift down with weight $G_{r+1}/G_r$. Kill the last row.
The input spaces are disjoint coordinate summands and the images
lie in pairwise disjoint coordinate summands. Hence $\norm A\le\max(\norm{q(t)},\vartheta)$.

On $Jt^ie$, the terms of $h_{1,i}$ in the first head give exactly
$Jq(t)t^ie$. The other terms have norm at most
$\Gamma(1+\beta)$, since each extra gap column of row zero has index below $d'$
and norm at most $\Gamma$.
Put $\kappa=\sum_{i<d}\norm{\xi_i}$, where $\xi_i$ are the coefficient
functionals of the old basis. The error on the first copy is at
most $\kappa\Gamma(1+\beta)$. On the gaps there is no error.
On the last head both actions vanish since $b_m=0$. For $1\le r<m$
and $i<d$, applying $S^c$ to the recursion solved for
$G_r\phi_{r,i}$ gives
\[
 G_r S^c\phi_{r,i}
   =h_{r+1,i}-b_r\sum_{j=0}^\ell \widehat q_j h_{r,i+j}.
\]
The new coordinate of $h_{r+1,i}$ is $G_{r+1}\phi_{r+1,i}$.
Since $G_{r+1}/G_r=\vartheta$, subtraction leaves
\[
 (S^c-A)\phi_{r,i}
        =\frac{b_{r+1}-b_r}{G_r}\sum_{j=0}^{\ell}\widehat q_jh_{r,i+j}.
\]
Write $I_d:\ell^p_d\to\ell^p_{d'}$ for the coordinate
inclusion. The error on the whole head is
$(b_{r+1}-b_r)A_rq(F)I_d/G_r$. By \eqref{A} its norm is at most
$K_0\beta/(m-1)$. The images of different heads may overlap.
For input components $x_1,\ldots,x_{m-1}$ on these heads we use
\[
 \sum_{r=1}^{m-1}\norm{x_r}
 \le (m-1)^{1-1/p}\left(\sum_{r=1}^{m-1}\norm{x_r}^p\right)^{1/p}.
\]
Summing their images by the triangle inequality therefore gives
\begin{equation}\label{ce}
           \norm{S^c-A}\le\kappa\Gamma(1+\beta)+
                         \frac{K_0\beta}{(m-1)^{1/p}} .
\end{equation}
This estimate also holds at $p=1$, when the input norm is just the
sum over the coordinate spaces.

\smallskip
\noindent\emph{Short powers and the order of choices.}
The last coefficient of the first head contributes at most
$\kappa\gamma\Gamma\rho^d$ to $\norm{S-D}$. On a later head the
only difference is at the last coordinate. Its image is
\[
 G_r^{-1}\left(h_{r,d}-b_r\sum_{j=0}^{\ell}\widehat q_jh_{r-1,d+j}\right).
\]
These are gap columns of index at most $d'$. Since $G_{r-1}\le G_r$,
the norm is at most $\gamma\rho^{d'}(1+\beta)$. At the end of a gap
the image is zero in the last row. For $0\le r<m$, \eqref{A} gives
\[
 \norm{S\phi_{r,c-1}}
 =\frac{\norm{h_{r+1,0}}}{\gamma G_r\rho^{c-1}}
 \le\frac{K_0}{\gamma\rho^{c-1}}\frac{G_{r+1}}{G_r}
 \le\frac{K_0\vartheta}{\gamma\rho^{c-1}} .
\]
The first ratio $G_1/G_0$ equals one. The remaining ratios
equal $\vartheta$. Summing over the $m$ exits and the $m$
new heads, and including the first head, gives
\begin{equation}\label{cb}
 \norm{S-D}\le\kappa\gamma\Gamma\rho^d+
             m\gamma\rho^{d'}(1+\beta)+\frac{mK_0\vartheta}{\gamma\rho^{c-1}}.
\end{equation}

At the exit from row three to row four in Figure~\ref{arrays}(b), $b_4=0$ gives
$h_{4,0}=\Gamma\vartheta^3\phi_{4,0}$. Hence
\[
 \norm{S\phi_{3,c-1}}
 =\frac{\Gamma\vartheta^3}{\gamma G_3\rho^{c-1}}
 =\frac{\vartheta}{\gamma\rho^{c-1}} .
\]
Had we given every gap the same scale $\gamma\Gamma$, the
numerator would be unchanged and the norm would be
$\vartheta^3/(\gamma\rho^{c-1})$.

We now choose the parameters in the general case. Put $\Delta=\delta_d(\eta)$ as in Section~\ref{chains}.
In \eqref{ce} we first make each term at most $\epsilon/2$.
Reducing $\gamma$ makes the first two terms of \eqref{cb}
smaller but increases the last. We can offset that
increase with $c$, which does not occur in \eqref{ce}. Explicitly,
choose in order
\[
 \begin{aligned}
 \Gamma&=\min\{1,\epsilon/(2\kappa(1+\beta))\},\\
 m&=\max\{2,1+\lceil(2K_0\beta/\epsilon)^p\rceil\},\\
 \gamma^{-1}&=\max\{\rho^{d'},\,2(\kappa\Gamma\rho^d+
                          m\rho^{d'}(1+\beta))/\Delta\}.
 \end{aligned}
\]
Take the least integer $c>d'$ satisfying
\begin{equation}\label{length}
                 \rho^{c-1}\ge\frac{2mK_0\vartheta}{\gamma\Delta}.
\end{equation}
The first two terms in \eqref{cb} now sum to at most $\Delta/2$,
and the last is at most $\Delta/2$. This proves \eqref{low}
and \eqref{convgoal}. We may increase $m$ before choosing $\gamma$.

\Needspace{9\baselineskip}
For $q=1$, $\epsilon=R^{-2}$ and $\vartheta=1+R^{-2}$ we obtain
\[
 \Gamma^{-1}=4\kappa R^2,\qquad K_0=(8C_t\kappa+1)R^2+1,\qquad
 m=O(R^{4p}),\qquad \gamma^{-1}=O(m).
\]
Here $\kappa\ge1$ since the first coefficient functional takes
value one on the unit vector $e$. The bound for $m$ still holds
if we impose $m\ge R+1$ in taking the maximum. The right side
of \eqref{length} is $O(R^{8p+2})$. The input block and $\eta$
are fixed, so $\rho>1$ and $\Delta>0$ are fixed. Taking logarithms
gives the asserted bound on the least admissible $c$.
\end{proof}

\smallskip
\noindent\emph{Remark on the cost of the taper.}
Why did we sum the errors of the heads in \eqref{ce} even
though they need not overlap completely? The row length grows only
logarithmically with $m$ when the input block, $q,\eta,\Gamma,\vartheta$
are fixed and $\gamma$ is chosen as above. The estimate already obtained suffices.
For fixed parameters we can measure the overlap more precisely
by grouping the images by output row.
Assume $\beta>0$ and put $a=\beta/\vartheta<1$.
Write $x=(x_1,\ldots,x_{m-1})$ and omit the common factor
$-1/(m-1)$ from the error on these heads. The remaining sum is
$\sum_j A_jq(F)I_dx_j/G_j$. In the expansion of $A_j$ by the
recursion above, the part in row $i$, $1\le i\le j$, comes from
$\Delta_i$ followed on its right by $j-i$ factors of norm at most
$\beta$. Since $\norm{\Delta_i}\le G_i$ and
$G_i/G_j=\vartheta^{i-j}$, the norm in row $i$ is at most
\[
                 \beta\sum_{j=i}^{m-1}a^{j-i}\norm{x_j}.
\]
For each fixed difference $j-i$ the $\ell^p$ norm of the shifted
list of input norms is at most $\norm x$. Summing over these
differences bounds all positive rows together by
$\beta\norm x/(1-a)$. Row zero comes from $A_0$ followed by $j$
factors. Its contribution is at most
\[
 \sum_{j=1}^{m-1}\frac{C_t\beta^{j+1}}{\Gamma\vartheta^{j-1}}
       \norm{x_j}
 \le\frac{C_t\beta^2}{\Gamma}
      \norm{(a^k)_{k\ge0}}_{p'}\norm x ,
\]
where\phantomsection\label{sym:exponent} $p'$ is the conjugate exponent, with $p'=\infty$ at $p=1$.
Restoring the common factor gives a bound of order $1/(m-1)$
for the taper alone with $t,q,\Gamma,\vartheta$ fixed.
At $\beta=0$ the taper error vanishes.
For the identity conversion, however, $\beta=1$ and
$\vartheta=1+R^{-2}$, so $(1-a)^{-1}=R^2+1$ and our choice gives
$\Gamma^{-1}=4\kappa R^2$. The constant in this finer estimate
is therefore not uniform in $R$.

\subsection*{Repeating the approximation}
To return $R$ times with a total error tending to zero, we want
the error of a single return to be $o(1/R)$. We must also control
the amplification of these errors. The choice $R^{-2}$ for both
the accuracy and the excess of $\vartheta$ over one ensures that
$(1+2R^{-2})^R\le e^{2/R}$.

\Needspace{12\baselineskip}
\begin{lemma}\label{many}
Fix a block $(K,t,e)$ with $\norm t\le3$, a polynomial $q$ and
$0<\eta\le1$. We can make a first application of Lemma~\ref{convert}
with target $q$ and then, for every sufficiently large integer $R$,
a second with target $1$. Both satisfy \eqref{low} with tolerance
$\eta$. \phantomsection\label{sym:individual}The resulting block with operator $U$ and composite
insertion $J$ has times $k_h=c+hL<\dim E_U$, $1\le h\le R$, with
\begin{align}
 &L>c>d,\qquad \frac{4L}{H_R\Phi(L+1)}\le1,\label{ktime}\\
 &\max_h\norm{U^{k_h}J-Jq(t)}\le3\eta,\qquad
   \max_h\norm{U^{k_h}}\le C_q.\label{manyest}
\end{align}
Here $E_U$ denotes the space of $U$, and $C_q$
depends only on $q$.
\end{lemma}
\begin{proof}
Use $q$ with $\vartheta=2+|q|_0$ and $\epsilon=\eta$ first.
Write $S,J_1,c$ for the resulting data. Then
$\norm{S^c}\le C'_q$ with
$C'_q=3+|q|_0+\sum_j|\widehat q_j|3^j$, where $q(z)=\sum_j \widehat q_jz^j$.
Keep this entire block fixed, including its dimension and basis.
Next use the constant polynomial $1$ with parameters $R^{-2}$
and $1+R^{-2}$ as in Lemma~\ref{convert}, writing $J_2$ for
the second insertion and $L$ for the row length. Thus
\[
  \norm{U^L}\le1+2R^{-2},\qquad
  \norm{U^LJ_2-J_2}\le R^{-2}.
\]
Since $L$ exceeds the dimension of the space of $S$, we have
$L>c$. The short powers at this step include $c$. On the extra shifts the $c$th power of the comparison has norm at most two. Thus we have
$\norm{U^c}\le C'_q+2$ and
$\norm{U^cJ_2-J_2S^c}\le\eta$. For $R\ge2$ and $1\le h\le R$,
\[
 \norm{U^{hL}}\le e^{2/R},\qquad
 \norm{U^{hL}J_2-J_2}\le h e^{2/R}R^{-2}.
\]
Indeed,
\[
       (U^{hL}-I)J_2=\sum_{i=0}^{h-1}U^{iL}(U^L-I)J_2 .
\]
For $J=J_2J_1$,
write the error on the old space as
\begin{align*}
 U^{c+hL}J-Jq(t)
 &=U^c(U^{hL}J_2-J_2)J_1\\
 &\quad +(U^cJ_2-J_2S^c)J_1+J_2(S^cJ_1-J_1q(t)).
\end{align*}
Its norm is at most $(C'_q+2)e^{2/R}/R+2\eta$.
Require $m\ge R+1$ in the second construction when choosing the
number of rows. Then $c+RL<(m+1)L$. The first term of the error
bound is at most $\eta$ for all sufficiently large $R$.
The listed powers have norms at most $C_q=e(C'_q+2)$, independently of the first output.

It remains to verify the spacing condition. Let $D$ be the
dimension of the fixed space of $S$. In the second construction
$\rho=2^{1/D}$ and $K_0\ge R^2$. Since $\gamma,\Delta\le1$,
\eqref{length} gives
\begin{equation}\label{lowerlength}
          2^{(L-1)/D}\ge R^2,\qquad
          L-1\ge\frac{2D\log R}{\log2}.
\end{equation}
In particular $L\to\infty$. On the other hand
$L=O(1+\log R)$ by Lemma~\ref{convert}, even with $m\ge R+1$.
As $H_R\ge\log(R+1)$, the ratio $L/H_R$ is bounded with the
first output fixed. Thus
\[
          \frac{4L}{H_R\Phi(L+1)}\longrightarrow0 .
\]
The bound on $L/H_R$ may depend on the entire output of the
first conversion.
It affects only how large we must take $R$. The bound in
Lemma~\ref{packet} is the same for every block.
\end{proof}

\Needspace{8\baselineskip}
\subsection*{What would a common gap scale cost?}
The estimate for $L$ rests on a particular choice of scales.
Could one keep the same linear taper and make do with a single
scale in all gaps by adjusting the number of rows?

In the second conversion fix the entire input block and the
tolerance $\eta$ for the short powers as $R$ varies. Let $D$
be the input dimension and set $\rho=2^{1/D}$, $q=1$,
$\epsilon=R^{-2}$ and $\vartheta=1+\epsilon$.
Write $U$ for the operator on the new rows of length $L$,
$D_0$ for its comparison and $J$ for the input insertion. Keep the head scales
$G_j=\Gamma\vartheta^{j-1}$ for $1\le j\le m$ and the taper
$b_j=(m-j)/(m-1)$. We first show that the two estimates
\eqref{convgoal} alone require many rows, whatever the gaps.

Put $x=Je$, $y=\phi_{1,0}$ and $z=\phi_{2,0}$. Since
$U^Lx=x+\Gamma y$, the approximation on the first copy gives
$\Gamma\le\epsilon$. Applying $U^L$ to
$\Gamma y=h_{1,0}-h_{0,0}$ gives
\[
 \Gamma U^Ly=h_{2,0}-h_{1,0}
       =-\frac{x+\Gamma y}{m-1}+\Gamma\vartheta z .
\]
With $v=1/((m-1)\Gamma)$ this reads
$U^Ly=-v(x+\Gamma y)+\vartheta z$. Thus the coefficients of $x$
in $U^Lx$ and $U^Ly$ have opposite signs. Subtracting makes their
contributions add, giving
\[
 U^L(x-y)=(1+v)x+\left(\Gamma+\frac1{m-1}\right)y-\vartheta z .
\]
Since $x,y,z$ are disjoint unit vectors, $\norm{x-y}=2^{1/p}$.
Dropping the middle component and using convexity gives
\[
 \frac{1+v+\vartheta}{2}
 \le\left(\frac{(1+v)^p+\vartheta^p}{2}\right)^{1/p}
 \le\norm{U^L}\le\vartheta+\epsilon .
\]
Hence $v\le3\epsilon$ and $m-1\ge1/(3\epsilon^2)=R^4/3$.

Now take every gap column to be $a\rho^i\phi_{j,i}$ with the same
$a>0$. At the end of the first new head and at the last gap exit
before row $m$ we have, since $b_1=1$ and $b_m=0$,
\[
\begin{aligned}
 (U-D_0)\phi_{1,D-1}
   &=\frac{a\rho^D}{\Gamma}(\phi_{1,D}-\phi_{0,D}),\\
 (U-D_0)\phi_{m-1,L-1}
   &=\frac{\Gamma\vartheta^{m-1}}{a\rho^{L-1}}\phi_{m,0}.
\end{aligned}
\]
Each scalar is at most $\eta$ by \eqref{low}. Multiplying cancels
$a$ and $\Gamma$, so that
\[
 \rho^{L-1}\ge\rho^D\vartheta^{m-1}/\eta^2,\qquad
 L-1\ge\frac{D(m-1)\log(1+R^{-2})}{\log 2}
       \ge\frac{DR^2}{6\log 2}.
\]
We used $\log(1+t)\ge t/2$ for $0\le t\le1$.

Could different probabilities compensate for this spacing?
For any $T$ satisfying \eqref{growth}, the necessary condition
\eqref{spacing} in Section~\ref{means} holds for all probabilities
on $k_h=c+hL$, $1\le c\le L$. Since $t/(1+\log(3Rt))$ increases
for $t\ge1$ and $H_R\le1+\log R$, the lower bound $L\ge R^2/6$
for large $R$ yields
\[
 \mathcal M(T)^p\ge
 \frac{R^2}{6(1+\log R)(1+\log(R^3/2))}\longrightarrow\infty .
\]
Thus no choice of probabilities gives a uniform mean on these
lists. The obstruction uses the stated taper, head scales,
accuracy and common gap factor. The logarithmic length obtained
with varying gap factors is a sufficient choice. The argument
does not require every successful spacing to be logarithmic.

For the particular row count in the proof of Lemma~\ref{convert}, $K_0$ has order $R^2$
and $m$ has order $R^{4p}$. The same calculation then gives a
lower bound of order $R^{4p-2}$ for the common-scale length.
This order suffices as well. Set $a=\gamma\Gamma$ with $\gamma$
as in the proof of Lemma~\ref{convert}. The gap columns are no
larger, so the head estimates persist, and a whole-row shift on
the gaps now has weight one. At an exit the ratio
$G_{j+1}/\Gamma=\vartheta^j$ is at most $\vartheta^{m-1}$.
Thus \eqref{cb} holds with $\vartheta^{m-1}$ in place of
$\vartheta$ in its last term. Taking logarithms in \eqref{length} with this replacement gives
\[
       L-1=\frac{D(m-1)\log\vartheta}{\log2}+O(1+\log R)
\]
for the least integer meeting this sufficient condition, since
$mK_0/\gamma$ grows at most polynomially in $R$. The factor $G_j$ in our gaps leaves just the ratio
$G_{j+1}/G_j$ and gives the logarithmic length used in Lemma~\ref{many}.

\Needspace{8\baselineskip}
\section{The construction and the limit}\label{tower}

Each cycle consists of two separations, two conversions and the
addition of weighted shifts. We use the specific constructions
in the proofs of Lemmas~\ref{split}, \ref{convert} and~\ref{many}.
The lengths chosen there matter again in
Sections~\ref{final} and~\ref{consequences}, as does the comparison
of the whole row power in \eqref{ce}.

The order of the two separations comes from
\cite[Section~5.b]{B}. In cycle $j$ let $\mu_j$ be the positive
lower bound in Lemma~\ref{split}(2) on the output of the first
separation. The tests giving this bound are polynomials on that
output. Their transfer to later spaces therefore starts with
the \emph{second} separation, when $\mu_j$ is known.

\subsection*{A terminal extension}
One copy of $B_j$ would give the lower bound for the full
norm for $k\le j$. To retain the bound on a subspace of unknown
finite codimension we want a growing space of vectors on which
the $k$th power acts as a multiple of an isometry. We therefore
append $j$ copies of $B_j$ after Lemma~\ref{many} in cycle $j$. Given an input block $(K,t,e)$ of dimension
$d$, the comparison operator for this step is
\[
                  D=t\oplus\bigoplus_{\nu=1}^j B_j .
\]
Connect the last vector $t^{d-1}e$ to a nonzero small multiple of
$f_j$ in the first new copy. In each copy except the last, connect
$f_0$ to a nonzero small multiple of $f_j$ in the next copy.
Here connecting means changing the image of the specified vector
from zero to the indicated image, without changing the images of
the other basis vectors. The new operator $S$ is a single nilpotent
chain with generator $Je$ because each $B_j$ runs from $f_j$ to
$f_0$ with positive weights. To specify the links, let $\xi_{d-1}$
be the last coefficient functional of the old chain and put
$\Delta=\delta_d(\eta)$. Take the first multiplier to be
$\Delta/(2j\max(1,\norm{\xi_{d-1}}))$ and each of the remaining
$j-1$ multipliers to be $\Delta/(2j)$. Each rank-one change then
has norm at most $\Delta/(2j)$, so $\norm{S-D}\le\Delta/2$
and \eqref{low} holds.

\subsection*{Transferring a test through one copy}
We use the normalization of \cite[Lemma~5.1]{B} with the
coefficient bound of Section~\ref{chains}.
In either conversion and in the terminal extension, the embedding
$V$ is the single coordinate insertion $J$. Write $Q$ for its
coordinate projection. Even if the short powers were reproduced
exactly, $g(D)$ would still act on the added shifts. On each
of them its norm is at most $2|g|_{1/p}$ by Section~\ref{chains}.
Thus for a test $g$ on the old block,
\[
 \begin{aligned}
 \norm{g(S)-Jg(t)Q}
 &\le\norm{g(S)-g(D)}+\norm{g(D)-Jg(t)Q}\\
 &\le\eta|g|_0+2|g|_{1/p}\le(2+\eta)|g|_{1/p}.
 \end{aligned}
\]
Here the first term uses \eqref{lowpoly}. Replacing $g$ by
$g/\max(1,\norm{g(S)})$ makes it a test on the new block, keeps
its weighted coefficient norm at most $|g|_{1/p}$ and gives error at
most $6|g|_{1/p}$ for $\eta\le1$. Indeed $Jg(t)Q$ has norm at most one, so the
normalization changes the operator by at most its distance to
this target. The degree stays below the old dimension.

\Needspace{9\baselineskip}
\subsection*{One cycle}
Choose\phantomsection\label{sym:cycle} a sequence $(q_j)_{j\ge1}$ in which every polynomial with
coefficients in $\mathbb Q+\mathrm i\mathbb Q$ occurs infinitely
often. For example, fix an enumeration and concatenate its initial
segments of lengths $1,2,\ldots$. Start with the truncated unit forward shift on $\ell^p_3$,
with first unit vector as generator. \phantomsection\label{sym:level}Number the successive blocks
$(K_n,T_n,e_n)$ from $n=0$ and put $d_n=\dim K_n$. \phantomsection\label{sym:step}Denote by
$V_n:K_n\to K_{n+1}$ the chosen isometric embedding. Write $D_{n+1}$ for the comparison at this step.
At\phantomsection\label{sym:tail} every step $n\to n+1$ use \eqref{low} with $\eta_n=2^{-n-6}$.
Every comparison contains one or two copies of $T_n$ and shifts
of norm at most two. Consequently
\[
          \sup_n\norm{T_n}\le 2+\sum_{n\ge0}\eta_n<3,\qquad
          \tau_n:=\sum_{l\ge n}\eta_l=2^{-n-5}.
\]
Thus Lemma~\ref{many} is available at every cycle. Put
$r=r_j=5(j-1)+1$. \phantomsection\label{sym:tolerances}At the first separation use \eqref{splitgoal}
with accuracy
\[
 \alpha_j=2^{-j-8}\min(1,\mu_1,\ldots,\mu_{j-1}),
\]
taking the minimum to be one at $j=1$. \phantomsection\label{sym:pairing}Record the constant
$\mu_j>0$ from the second part of Lemma~\ref{split} on this new
block $K_r$. The accuracy at the second separation is
$\zeta_j=2^{-j-8}\min(1,\mu_1,\ldots,\mu_j)$.
\Needspace{12\baselineskip}
The five enlargements are as follows.
\[
 \begin{array}{cll}
 \text{New level}&\text{Operation}&\text{Choice}\\ \hline
 r &\text{First separation}&\text{Use }\alpha_j,\ \text{then record }\mu_j.\\
 r+1&\text{Second separation}&\text{Use }\zeta_j.\\
 r+2&\text{Approximate }q_j&\text{Fix the block and }c_j.\\
 r+3&\text{Approximate }1&\text{Choose }R_j,L_j\text{ and } k_{j,h}=c_j+hL_j.\\
 r+4=5j&\text{Extend the chain}&\text{Append }j\text{ copies of }B_j.
 \end{array}
\]
In\phantomsection\label{sym:conversion} the two applications of Lemma~\ref{convert} use
$\epsilon_j=\min(\eta_{r+1},\eta_{r+2})$ as the tolerance for
\eqref{low}. Use $\epsilon_j$ and $R_j^{-2}$ respectively in
\eqref{convgoal}, as in Lemma~\ref{many}. After the first output
is fixed take $R_j\ge\max(2,j)$ large enough for \eqref{ktime}
and \eqref{manyest} to hold. In particular all
$k_{j,h}$, $1\le h\le R_j$, are less than $d_{r+3}$. At every subsequent enlargement
they will therefore be among the short powers.

\subsection*{The limit}
We give the limit argument of \cite[Proposition~5.3]{B} with
the estimates for the additional shifts.
Use\phantomsection\label{sym:limit} $V_{m,n}=V_{m-1}\cdots V_n$ for $m>n$ and $V_{n,n}=I$.
Identify\phantomsection\label{sym:operator} each $K_n$ with its isometric image in the next space and
complete their union to form $X$. Denote the inclusions by $\iota_n$.
Then $\iota_m V_{m,n}=\iota_n$. The space is separable and infinite
dimensional, and for $p=2$ the inner products agree on the nested
spaces, so the completion is Hilbert.

At a separation each coordinate insertion $J$ satisfies
$D_{n+1}J=JT_n$. The embedding $V_n$ is the sum of the two
insertions times $2^{-1/p}$, so it too satisfies $D_{n+1}V_n=V_nT_n$.
At the other steps $V_n$ is the single insertion.
We use $V_n$ to form the limit and retain the individual
insertions to act on the copies separately.
In particular, for $k\le d_n$, \eqref{low} gives
\[
       \norm{T_{n+1}^k V_n - V_n T_n^k}\le\eta_n .
\]
For $x\in K_n$, the vectors $\iota_m T_m V_{m,n}x$ are Cauchy by
telescoping. Their limit defines $T\iota_n x$, consistently under
the embeddings. The bound $\norm T\le3$ extends this definition
to $X$. For each fixed $k$, $\iota_m T_m^k V_{m,n}x$ tends to
$T^k\iota_n x$. Indeed the case $k=1$ gives
$\norm{T\iota_m-\iota_m T_m}\le\tau_m$. For $k\ge1$,
\[
 T^k\iota_m-\iota_m T_m^k
    =\sum_{i=0}^{k-1}T^{k-1-i}(T\iota_m-\iota_m T_m)T_m^i
\]
has norm at most $k3^{k-1}\tau_m$, which tends to zero for
fixed $k$.

That estimate would cost too much for the times $k_{j,h}$.
For $k\le d_n$ we can compare successive $k$th powers directly.
For $m>n$ the exact difference is
\[
 T_m^kV_{m,n}-V_{m,n}T_n^k
 =\sum_{l=n}^{m-1}V_{m,l+1}
       (T_{l+1}^kV_l-V_lT_l^k)V_{l,n}.
\]
Every outer map is an isometry and $k\le d_n\le d_l$.
The norm is thus at most $\sum_{l=n}^{m-1}\eta_l$,
independently of $k$ in this range.
Letting $m\to\infty$ gives
$\norm{T^k\iota_n-\iota_n T_n^k}\le\tau_n$ simultaneously for
$0\le k\le d_n$.

Consequently, for $\deg g\le d_n$ we obtain
\begin{align}
 \norm{g(T)\iota_n-\iota_n g(T_n)}&\le \tau_n |g|_0,\label{limitcopy}\\
 \norm{g(T)}&\le\max(\norm{g(T_n)},2|g|_{1/p})+\tau_n|g|_0.\label{limitnorm}
\end{align}
For the second inequality iterate \eqref{globalstep}. Since
$\deg g\le d_l$ for $l\ge n$, the same bound $2|g|_{1/p}$ enters
each maximum and the errors sum to at most $\tau_n|g|_0$.
The resulting estimate on $\norm{g(T_m)}$ holds for every $m\ge n$.
Passing to the limit on each vector of the dense union gives
\eqref{limitnorm}. In particular a test from any level has norm
at most three when evaluated at $T$.

\subsection*{Identifying the space}
At each separation a unit coordinate becomes two coordinates
of size $2^{-1/p}$. Where does this happen without changing the
vector represented? A normalized indicator of an interval is
the sum of the normalized indicators of the two halves with
exactly these coefficients. We use dyadic subdivision as in
\cite[Section~8]{MG}, giving each fresh coordinate an interval
of its own in $(0,1)$.
In addition to the three initial coordinates, list every new
coordinate outside the one or two designated copies of the
previous space at each enlargement. This is a countably infinite
list. Partition $(0,1)$, up to endpoints, into intervals of
lengths $2^{-i}$, $i=1,2,\ldots$, and assign one to each member
of the list in order, starting with the initial coordinates.
Represent the coordinate belonging to $I$ by $|I|^{-1/p}\mathbf1_I$.
At a single insertion keep its interval. At a separation use the
two halves $I_-,I_+$ for its two copies, since
\[
 2^{-1/p}\big(|I_-|^{-1/p}\mathbf1_{I_-}
             +|I_+|^{-1/p}\mathbf1_{I_+}\big)
                  =|I|^{-1/p}\mathbf1_I .
\]
At every level the current intervals are disjoint. We thus have
compatible isometries into $L^p(0,1)$. Each assigned interval
is bisected infinitely often. The union contains all dyadic step
functions on that interval and hence is dense there. Finite sums
over the assigned intervals are dense in $L^p(0,1)$, since the
sum of the integrals of $|f|^p$ over the omitted intervals tends
to zero for every $f\in L^p(0,1)$. This identifies the completion
isometrically with $L^p(0,1)$.

\Needspace{14\baselineskip}
\subsection*{The lower bound on restrictions}
Fix $k\ge1$ and a closed subspace $M\subset X$ of finite codimension.
In cycle $j$ with $j\ge k$, the $j$ coordinate vectors $f_k$ of
the terminal extension span a space $F_j\subset K_{5j}$ of dimension
$j$. Each of these vectors reaches $f_0$ on its $k$th step,
before it can use an outgoing link. By \eqref{Bpower} the
images are exactly $w_k f_0$ in distinct copies. Thus in
both the input and the output we add $p$th powers of the
coordinate norms, giving
\[
 \norm{T_{5j}^k v}=w_k\norm v\qquad(v\in F_j).
\]
Since $k\le d_{5j}$, \eqref{limitcopy} gives
\[
 \norm{T^k\iota_{5j}v}\ge\big(w_k-\tau_{5j}\big)\norm v
                              \qquad(v\in F_j).
\]
For $j>\codim M$ the quotient map $X\to X/M$ has a nonzero
kernel on $\iota_{5j}F_j$. Choose a unit vector in this kernel.
Letting $j\to\infty$ with $k$ and $M$ fixed gives
$\norm{T^k|_M}\ge w_k$. This proves \eqref{growth}.

\section{Every nonzero vector is cyclic}\label{cyc}

A vector $x$ is cyclic if its polynomial orbit
$\{g(T)x:g\in\C[z]\}$ is dense in $X$. By Hahn--Banach, for a
nonzero $x$ it suffices to find, for each nonzero $y\in X^*$,
a polynomial $g$ for which $\Re y(g(T)x)>0$.

Why not approximate $x$ in one of the finite spaces and use
Lemma~\ref{split} there? Its positive lower bound $\mu_j$
depends on the space. Even though our approximation error
tends to zero, we have no estimate of its ratio to $\mu_j$.
We shall use two accuracies. A fixed, rather rough approximation
determines $j$. We then improve the approximation to $x$ in
later spaces while using the \emph{same} pairing bound on
the many copies of the fixed space. We adapt the averaging
in \cite[Lemma~5.4 and Proposition~5.5]{B}.
When $p=1$ we have no reason to assume norm approximation of
arbitrary dual functionals by functionals from the finite spaces.
We shall only need the restrictions of $y$. For a related use of
conjugate exponents on the copies see
\cite[Section~6, (5)--(6) and Lemmas~6.1--6.2]{MG}.

\subsection*{The copies of a fixed block}
Fix\phantomsection\label{sym:paths} $r=r_j$ and $N=5l$ with $l\ge j$. A path $\omega$ selects
one copy at each separation between levels $r$ and $N$ and the
unique copy at every other step. Let $\Omega$ be the set of paths,
$H=|\Omega|$ and $\E$ the uniform average on $\Omega$.
This average is over copies. The probabilities $\pi_h$ of
Section~\ref{means} are used only for the choice of a time.
Let\phantomsection\label{sym:pathmaps} $J_\omega:K_r\to K_N$ be the composition of the indicated
coordinate insertions and $Q_\omega:K_N\to K_r$ the composition
of their projections in reverse order.

The ranges of the $J_\omega$ are disjoint coordinate spaces.
Indeed, two paths occupy different copies at the last separation
where they differ. Subsequent common insertions preserve
disjointness. Each separation contributes the factor $2^{-1/p}$
to the embedding. Expanding its product gives
\[
                 V_{N,r}=H^{-1/p}\sum_{\omega\in\Omega}J_\omega .
\]
To recover a vector from any copy of this embedding we must
multiply its projection by $H^{1/p}$. To recover the pairing
upon averaging, the remaining factor must be $H^{1-1/p}$.
Accordingly,\phantomsection\label{sym:pullbacks} for $v\in K_N$ and $y\in K_N^*$ put
\[
 W_\omega v=H^{1/p}Q_\omega v,\qquad
 Y_\omega y=H^{1/p'}yJ_\omega,\qquad
 \frac1p+\frac1{p'}=1 ,
\]
where $1/p'=0$ at $p=1$. We have
\begin{equation}\label{pull}
 \begin{aligned}
 W_\omega V_{N,r}&=I,& \E Y_\omega y&=yV_{N,r},\\
 \E\norm{W_\omega v}^p&\le\norm v^p,&
 \E\norm{Y_\omega y}^2&\le\norm y^2 .
 \end{aligned}
\end{equation}
Indeed $Q_\omega J_\nu$ is the identity for $\nu=\omega$ and zero
otherwise. The estimate for $W_\omega$ follows
from $\sum_\omega\norm{Q_\omega v}^p\le\norm v^p$. For $1<p\le2$ the disjoint
copies give $\sum_\omega\norm{yJ_\omega}^{p'}\le\norm y^{p'}$.
Indeed the sum on the left counts the $p'$th powers of the
absolute values of the coordinates of $y$ in those copies.
Since $p\le2$, we have $p'\ge2$. Thus H\"older's
inequality on the probability space of paths gives
\[
 \big(\E\norm{Y_\omega y}^2\big)^{1/2}
 \le\big(\E\norm{Y_\omega y}^{p'}\big)^{1/p'}
 =\left(\sum_\omega\norm{yJ_\omega}^{p'}\right)^{1/p'}
 \le\norm y .
\]
For $p=1$ the factor $H^{1/p'}$ is one and each restriction
has norm at most $\norm y$.

For\phantomsection\label{sym:assembly} arbitrary operators $A_\omega$ on $K_r$ put
$\mathcal A=\sum_\omega J_\omega A_\omega Q_\omega$. Then
\begin{equation}\label{pair}
 y(\mathcal A v)=\E\big[(Y_\omega y)(A_\omega W_\omega v)\big],
 \qquad
 \norm{\mathcal A}\le\max_\omega\norm{A_\omega}.
\end{equation}
The product of the two factors is $H$ and cancels the averaging
factor. For the norm estimate, disjointness gives
\[
 \norm{\mathcal A v}^p
 =\sum_\omega\norm{A_\omega Q_\omega v}^p
 \le\big(\max_\omega\norm{A_\omega}\big)^p\norm v^p .
\]
We can therefore choose different tests on different copies.
An error on each copy costs at most the largest error at that
level. In passing through successive levels we shall have to
add these maxima.

\Needspace{9\baselineskip}
\begin{lemma}\label{transfer}
Let $r=r_j$ and $N=5l$ with $l\ge j$. Assign any test
$g_\omega\in\cT(T_r)$ to each path and take
$A_\omega=g_\omega(T_r)$ in \eqref{pair}. There exists
$g\in\cT(T_N)$ with $\norm{g(T_N)-\mathcal A}\le\mu_j/8$.
\end{lemma}
\begin{proof}
At\phantomsection\label{sym:coordinate} a step from $n$ to $n+1$ denote the one or two coordinate
insertions and projections by $J_{n,b}$ and $Q_{n,b}$.
For each choice $\sigma$ of the part of a path from level
$n+1$ onwards, let $b\sigma$ denote that path with the preceding
choice $b$ attached. Starting with $A_{r,\omega}=g_\omega(T_r)$,
define
\[
          A_{n+1,\sigma}
        = \sum_b J_{n,b}A_{n,b\sigma}Q_{n,b}.
\]
Expanding these sums gives $A_{N,\varnothing}=\mathcal A$.

At level $n$ keep one test $g_{n,\nu}$ for each remaining path
$\nu$ from $n$ to $N$. Let $\mathcal E_n$ be the largest of the errors
$\norm{g_{n,\nu}(T_n)-A_{n,\nu}}$. We start with $\mathcal E_r=0$.
For fixed $\sigma$ the sum defining $A_{n+1,\sigma}$ changes in norm
by at most $\mathcal E_n$ if we replace each $A_{n,b\sigma}$ by
$g_{n,b\sigma}(T_n)$, since the copies are disjoint. Approximate
this new sum by a single test $g_{n+1,\sigma}$ using
\eqref{splitgoal} at a separation and the normalization of
Section~\ref{tower} at a single copy. Thus $\mathcal E_{n+1}$ is at most
$\mathcal E_n$ plus the largest error at this step. At level $N$ there is
only one remaining path, the empty path.

In cycle $i\ge j$ the second separation costs at most $\zeta_i$
and gives weighted coefficient norm at most $\zeta_i$. The next
three steps cost at most $6\zeta_i$ each, and none increases this
norm. The first separation of cycle $j$ is already complete at
level $r$. Thus $\alpha_j$, chosen before $\mu_j$ was known,
does not enter the estimate. Since both $\zeta_i$ for $i\ge j$
and $\alpha_i$ for $i>j$ are at most $2^{-i-8}\mu_j$, the total
error is bounded by
\[
 19\sum_{i=j}^{l}\zeta_i+\sum_{i=j+1}^{l}\alpha_i
 \le20\mu_j\sum_{i=j}^{\infty}2^{-i-8}
 \le\frac5{64}\mu_j<\frac18\mu_j.\qedhere
\]
\end{proof}

\Needspace{10\baselineskip}
\subsection*{The pairing with a functional}
Fix $\norm x=\norm y=1$ in $X$ and $X^*$, respectively. We show
that some polynomial $g$ satisfies $\Re y(g(T)x)>0$.
Set $\delta=10^{-5}$. Choose $j$ large enough that, writing $r=r_j$,
there are unit vectors $u,w\in K_{r-1}$ with
\[
 \norm{x-\iota_{r-1}u}<\delta,\qquad
                  \Re y(\iota_{r-1}w)>1-\delta.
\]
This uses density of the nested union and the definition of the
dual norm. A unimodular factor gives the desired real part.
Let $V=V_{r-1}$ be the first separation in this cycle. Keep $j$
fixed from now on.

At levels $N=5l$ tending to infinity, take unit $x_N\in K_N$
with $\iota_Nx_N\to x$ and put $y_N=y\iota_N$. On paths down to
$r$ put $v=W_\omega x_N$ and $f=Y_\omega y_N$. By \eqref{pull},
for all large $N$,
\[
 \E\norm{v-Vu}^p\le(2\delta)^p,\qquad
 \E\norm f^2\le1,\qquad \E\Re f(Vw)>1-\delta.
\]
Indeed, $W_\omega V_{N,r}=I$, so the first bound uses
$\norm{x_N-V_{N,r}Vu}<2\delta$. The last uses $\E f=y\iota_r$.
The mean of $\Re f(Vw)$ is thus close to its upper bound
$(\E\norm f^2)^{1/2}\le1$. We need to know that on most paths
$\norm f$ is close to one and $f$ nearly attains that norm at
$Vw$. Completing the square measures both losses at once. The quantity
\[
 B(f)=\norm f^2+1-2\Re f(Vw)
     =(\norm f-1)^2+2\big(\norm f-\Re f(Vw)\big)
\]
is a sum of two nonnegative terms, since $\norm{Vw}=1$. Its
expectation is less than $2\delta$. By Markov's inequality the
paths satisfying
\[
                 \norm{v-Vu}\le 1/8,\qquad B(f)\le 1/32^2
\]
have probability at least $1-(16\delta)^p-2\cdot32^2\delta>1/2$.
Call these paths good. For them
$|\norm f-1|\le1/32$ and $\norm f-\Re f(Vw)\le1/(2\cdot32^2)$,
so $\Re f(Vw)\ge1-2/32$.
On these paths $\norm v,\norm f\le2$ and
$\norm{Q_-v}\ge 2^{-1/p}-1/8>1/4$. Moreover
\[
  \norm{fJ_+}\ge 2^{1/p}\Re f(Vw)-\norm f
        \ge \sqrt2\,(1-2/32)-(1+1/32)>1/4 .
\]
Here we used $2^{1/p}Vw=J_-w+J_+w$,
$\Re f(J_-w)\le\norm f$ and $2^{1/p}\ge\sqrt2$. The estimates are independent of
the dimension and the number of copies.

\Needspace{12\baselineskip}
Use the second part of Lemma~\ref{split} on each good path and
the zero test on the others. Equation~\eqref{pair} gives
$\Re y_N(\mathcal A x_N)\ge\mu_j/2$. By Lemma~\ref{transfer}
there is a test $g_N$ with
$\Re y_N(g_N(T_N)x_N)\ge3\mu_j/8$. Since $|g_N|_0\le1$ and $\deg g_N<d_N$, the estimates
\eqref{limitcopy} and \eqref{limitnorm} give
\[
 \Re y(g_N(T)x)\ge 3\mu_j/8-\tau_N-3\norm{x-\iota_Nx_N}.
\]
The number $\mu_j$ is fixed, so the right side is positive for
all sufficiently large $N$. One such $g_N$ suffices. If the closure
of the polynomial orbit were a proper subspace, Hahn--Banach
would supply a unit functional annihilating it. This contradicts
the positive pairing and proves cyclicity.

\Needspace{10\baselineskip}
\section{From polynomial orbits to powers}\label{final}

In Section~\ref{cyc} we averaged over copies and combined the
tests from all the good paths into one polynomial. We now
average over times. Only one of the powers is to be used.
It must approximate the same polynomial on a prescribed
finite set of vectors.

Fix a polynomial $q$ in the enumeration and consider only those
cycles $j$ with $q_j=q$. \phantomsection\label{sym:cyclemean}For cycle $j$ use the times
$k_{j,h}=c_j+hL_j$ and probabilities $\pi_{j,h}=1/(hH_{R_j})$
in $\mathcal M$. Put $n=r_j+1$
and $m=n+2$. Thus $n$ is the level just before the two conversions
and $m$ the level immediately after them. At that level
Lemma~\ref{many} gives $\mathcal M(T_m)\le C_q$.

\subsection*{A bound uniform in all future levels}
Every $k_{j,h}$ is less than $d_m$. At every later step $l\ge m$,
the comparison $D_{l+1}$ is a coordinate sum of copies of $T_l$
and additional shifts. Its ordinary shifts have all the listed
power norms at most two, since $k_{j,h}\le d_l$.
Every new weighted backward shift, whatever its length, satisfies
Lemma~\ref{packet} by \eqref{ktime}. Consequently
\[
 \mathcal M(T_{l+1})
 \le \mathcal M(D_{l+1})+\eta_l
 \le\max\{\mathcal M(T_l),2,4^{1/p}\}+\eta_l .
\]
The first inequality is the perturbation estimate at the end
of Section~\ref{means}, applied to the whole list with error
$\eta_l$. The second follows from \eqref{maxmean}.
\phantomsection\label{sym:bound}Put $K_q=\max(C_q,2,4^{1/p})+1$.
Iteration gives $\mathcal M(T_l)\le K_q-1+\tau_m$ for $l\ge m$.
Hold $j$ fixed. For each vector in the dense union, pass to the
limit in the finite list of powers as in Section~\ref{tower}.
By continuity
\begin{equation}\label{meanfinal}
 \left(\sum_{h=1}^{R_j}\pi_{j,h}\norm{T^{k_{j,h}}x}^p\right)^{1/p}
         \le K_q\norm x \qquad(x\in X).
\end{equation}
The right side is independent of the occurrence of $q$.
We may now let $j$ increase through all those occurrences.

\subsection*{Convergence on each vector}
Fix $x$ in the union. For large $j$ we can write $x=\iota_n v$,
and $\deg q\le d_n$. We also have $x=\iota_m V_{m,n}v$,
where $V_{m,n}$ is the composite insertion in Lemma~\ref{many}.
For $k=k_{j,h}$ write
\begin{align*}
 (T^k-q(T))x
 &=(T^k\iota_m-\iota_m T_m^k)V_{m,n}v\\
 &\quad+\iota_m(T_m^k V_{m,n}-V_{m,n}q(T_n))v\\
 &\quad+(\iota_n q(T_n)-q(T)\iota_n)v .
\end{align*}
Apply \eqref{limitcopy} to $z^k$ at level $m$ and to $q$ at
level $n$. For the middle term use \eqref{manyest}. This gives
\[
 \max_{1\le h\le R_j}\norm{(T^{k_{j,h}}-q(T))x}
       \le(\tau_m+3\epsilon_j+\tau_n |q|_0)\norm x\longrightarrow0 .
\]
For\phantomsection\label{sym:error} $x\in X$ put
\[
 E_j(x)=\left(\sum_{h=1}^{R_j}\pi_{j,h}
                 \norm{(T^{k_{j,h}}-q(T))x}^p\right)^{1/p}.
\]
For every $u$ in the dense union, \eqref{meanfinal} gives
\[
  E_j(x)\le E_j(u)+(K_q+\norm{q(T)})\norm{x-u}.
\]
Take the upper limit in $j$ with $u$ fixed. The first
term tends to zero. Taking the infimum over $u$ then gives
$E_j(x)\to0$. For any fixed $x_1,\ldots,x_d\in X$ this yields
\begin{equation}\label{choice}
\begin{aligned}
 \min_{1\le h\le R_j}\max_{1\le i\le d}
         \norm{(T^{k_{j,h}}-q(T))x_i}^p
 &\le \sum_{h=1}^{R_j}\pi_{j,h}
               \sum_{i=1}^d\norm{(T^{k_{j,h}}-q(T))x_i}^p\\
 &=\sum_{i=1}^d E_j(x_i)^p\longrightarrow0 .
\end{aligned}
\end{equation}
Indeed, the maximum is bounded by the sum and the minimum by
the weighted mean. It matters that we took the sum over $i$
\emph{before} choosing $h$. Choosing a time separately for each
vector would not guarantee a common time.

Now let $q(z)=\sum_i\widehat q_i z^i$ have arbitrary complex
coefficients. Given $x_1,\ldots,x_d$ and $\epsilon>0$, choose
a polynomial $b$ of the enumeration by approximating the
coefficients of $q$ so closely that
\[
 \max_{a\le d}\norm{(q(T)-b(T))x_a}
 \le\max_{a\le d}\norm{x_a}\sum_i|\widehat q_i-\widehat b_i|3^i
 <\epsilon/2 ,
\]
using $\norm T\le3$. Apply \eqref{choice} with $b$ in place
of $q$ to make the other error less than $\epsilon/2$ for all
$d$ vectors at once. Since $k_{j,h}>d_{r_j+1}$, the common
time can be arbitrarily large. With one vector $x$ this puts
its polynomial orbit in its orbit closure. Section~\ref{cyc}
gives density for $x\ne0$, and Section~\ref{tower} gives
\eqref{growth}. This proves Theorem~\ref{main}. \hfill$\square$

Thus we can wait until we know the vectors, as we asked in
Section~\ref{intro}. With $q=1$ we can bring any prescribed
finite set back together. No strictly increasing sequence
of powers can converge strongly on the whole space, since
\eqref{growth} contradicts the uniform boundedness that this
would entail. We return to this distinction in
Section~\ref{consequences}.

\subsection*{Real scalars}
The construction in Theorem~\ref{main} also gives a real linear
operator on real $L^p(0,1)$ with the stated properties.
Indeed all the chain recursions use real coefficients when the
prescribed polynomials do. In Lemma~\ref{split} the two signs
separate real polynomials. The finite inverse in its proof has
real coefficients for real $f$. A change of sign makes the pairing positive.
Use the real Hahn--Banach theorem in Section~\ref{cyc}, changing
the sign of $w$ if needed, and enumerate the polynomials in
$\mathbb Q[z]$ in Section~\ref{tower}. The estimate on the
coefficients above now gives the real polynomial orbit. All the
norm estimates are unchanged. The escape argument in
Theorem~\ref{lpescape} uses a complex Hilbert space.

\subsection*{Why equal weights still fail in the limit}
Could the later enlargements remove the obstruction found for
$f_{k_R}$ in Section~\ref{means}? Fix the list for the moment.
At any cycle $j\ge k_R$ take $v_j$ to be the image under
$\iota_{5j}$ of $f_{k_R}$ in the last terminal copy of $B_j$.
No outgoing link is used in the first $k_R$ steps. Thus
\eqref{limitcopy} and \eqref{Bpower} give, for each $h$,
\[
 \left|\norm{T^{k_h}v_j}-\frac{w_{k_R}}{w_{k_R-k_h}}\right|
 \le\tau_{5j}.
\]
Since $\norm{v_j}=1$, letting $j\to\infty$ for this fixed
finite list gives
\[
 \sup_{\norm x\le1}\frac1R\sum_h\norm{T^{k_h}x}^p
 \ge\frac1R\sum_h\frac{w_{k_R}^p}{w_{k_R-k_h}^p}.
\]
The right side tends to infinity as $R\to\infty$ by the
calculation following Lemma~\ref{packet}. This rules out a
uniform bound with equal weights even for $T$ itself.

\subsection*{The endpoint of the construction}
Theorem~\ref{main} allows $\Phi$ to diverge arbitrarily slowly.
Why require divergence at all? Consider first the shifts with
$w_i=(i+1)^{1/p}$. For $N\ge k_R$, the input $f_{k_R}$ gives
for the uniform probabilities
\[
 \frac1R\sum_{h=1}^R\norm{B_N^{k_h}f_{k_R}}^p
   =\frac{k_R+1}R\sum_{i=0}^{R-1}\frac1{1+iL}
   \ge H_R ,
\]
since $(k_R+1)/R\ge L$ and $1+iL\le(i+1)L$.

For the lengths chosen here, a bound $\norm{T^k}^p\ge c_0(k+1)$
at every time, with $c_0>0$, would preclude a uniform bound for
the mean with \emph{any} probabilities. To see this, fix a
polynomial in the enumeration, take its successive occurrences
and use arbitrary probabilities on their lists. Put
\[
   \delta_j=\min_{1\le h\le R_j}
           \frac{\norm{T^{k_{j,h}}}^p}{k_{j,h}+1}.
\]
Suppress $j$ as in Section~\ref{means}. Since
$\mathcal M(T)^p\ge\pi_h\delta_j(k_h+1)$, summing after division
by $k_h+1$ gives
\[
 \delta_j\le\mathcal M(T)^p\sum_{h=1}^R\frac1{k_h+1}
           \le\mathcal M(T)^p\frac{H_R}{L}.
\]
By \eqref{lowerlength}, $H_R\le1+\log R$ and $R\ge2$,
\[
       \frac L{H_R}\ge\frac{2D\log R}{(\log2)(1+\log R)}
                 \ge\frac{2D}{1+\log 2}.
\]
The dimension $D$ of the first output tends to infinity over
successive occurrences of $q$. Thus any uniform bound as in
\eqref{meanfinal} forces $\delta_j\to0$. Since even the smallest
listed time tends to infinity, our operator satisfies
\[
             \liminf_{n\to\infty}\frac{\norm{T^n}^p}{n+1}=0 .
\]
This argument uses the lengths from the proof of Lemma~\ref{many}.
In particular the conclusion concerns this choice of return
times. It leaves open whether a different construction can give
$\norm{T^n}_\mu^p\ge n+1$ at every time.

\section{Further properties of the operator}\label{consequences}

In this section $T$ is the operator constructed on complex
$L^p(0,1)$, $1\le p\le2$.
We used several terminal copies to obtain a lower bound on
every restriction to a subspace of finite codimension.
The separations also provide many copies of every earlier block.
They give an exact statement about all polynomials.

\begin{proposition}\label{polyequal}
For each $g\in\C[z]$ and every closed subspace $M$ of finite
codimension in $X$,
\[
       \norm{g(T)|_M}=\norm{g(T)}_\mu=\norm{g(T)}_e=\norm{g(T)}.
\]
\end{proposition}
\begin{proof}
Fix $r=1+\codim M$. For $n$ with $d_n\ge\deg g$ take a unit
vector $v_n\in K_n$ with $\norm{g(T_n)v_n}=\norm{g(T_n)}$.
Choose $N>n$ so that at least $r$ paths run from $n$ to $N$.
This is possible since each separation doubles their number.
Select $r$ distinct paths with coordinate insertions $J_i$ as
in Section~\ref{cyc}. For each one,
\[
 \norm{g(T)\iota_NJ_i-\iota_NJ_i g(T_n)}
                   \le\tau_n |g|_0 .
\]
In fact, each single insertion $J$ along the path satisfies
$D_{l+1}J=JT_l$, so \eqref{lowpoly} gives a cost of
$\eta_l|g|_0$ at step $l$. Telescoping costs
$(\tau_n-\tau_N)|g|_0$, and \eqref{limitcopy} costs
$\tau_N|g|_0$ at the last level.

The quotient map into $X/M$ has a nonzero kernel on the span of
the $r$ disjoint unit vectors $\iota_NJ_i v_n$. Thus we can choose
$\sum_i|a_i|^p=1$ so that $x=\sum_i a_i\iota_NJ_i v_n\in M$.
Then $\norm x=1$ and $\norm{\sum_i a_i\iota_NJ_i g(T_n)v_n}
=\norm{g(T_n)}$ by disjointness. Hence
\[
       \norm{g(T)|_M}\ge\norm{g(T_n)}
                     -r^{1-1/p}\tau_n |g|_0 .
\]
We used $\sum_i|a_i|\le r^{1-1/p}$, with $r$ fixed. The norms $\norm{g(T)\iota_n}$ increase to
$\norm{g(T)}$ by density, and by \eqref{limitcopy} they differ
from $\norm{g(T_n)}$ by at most $\tau_n|g|_0$. Passing to the
limit proves the assertion about restrictions.

The inequalities $\norm{g(T)}_\mu\le\norm{g(T)}_e\le\norm{g(T)}$
from Section~\ref{intro} finish the proof.
\end{proof}

This gives another proof of \eqref{growth} for the operator
already constructed. Fix $k$ and use just the vector $f_k$ of
one terminal copy at each cycle $j\ge k$. As in
Section~\ref{tower}, $\norm{T^k}\ge w_k-\tau_{5j}$. Letting
$j\to\infty$ gives $\norm{T^k}\ge w_k$, and the proposition
applied to $g(z)=z^k$ gives the same bound on every restriction
of finite codimension. The proof in Section~\ref{tower} obtained
it directly from $j$ copies before we knew the proposition.

\Needspace{13\baselineskip}
\subsection*{Large powers along a subsequence}
What upper bound can hold for the operator just constructed?
The very gaps that make the transitions small yield long strings
of weights greater than one. Badea, Calderaro, Noor and
Viana Reis \cite[Section~5.e, p.~25]{Btwo} use the first gap
of a separation to prove unboundedness at dyadic times for
their operator. Here we take the full distance to the end of
that gap and estimate the growth in terms of the time taken.

At a separation with input dimension $d$ and row length $P$ put
$k=P-1-d$. From the choice of $P$ in Lemma~\ref{split},
\[
 \frac{P-1}{d}\ge d\log_2(1+\lambda)+12\log_2\lambda ,
\]
so $k\ge d^2$ since $\lambda\ge2$. Starting at column $d$
of the first gap, we reach its last column without crossing a
boundary. Thus $S^k\phi_{0,d}=\rho^k\phi_{0,P-1}$.
If the new level is $n$, then $S=T_n$ and $k<2dP=d_n$.
Apply \eqref{limitcopy} to $z^k$. Since $k/d\ge\sqrt{k}$,
\[
         \norm{T^k}\ge 2^{k/d}-\tau_n\ge2^{\sqrt{k}}-1 .
\]
The input dimensions tend to infinity, so one can select
strictly increasing such $k$. By
Proposition~\ref{polyequal}, along the same subsequence every
restriction to a subspace of finite codimension satisfies this
bound. On the other hand, Section~\ref{final} gives
$\liminf_n\norm{T^n}^p/(n+1)=0$.

There are two different growth questions here. On $L^p(0,1)$,
can an operator with every nonzero orbit dense satisfy
$\norm{T^n}\ge c(n+1)^{1/p}$ for some $c>0$ and every $n\ge1$?
For a given $0<a<1/p$, can such an operator satisfy
$c(n+1)^a\le\norm{T^n}\le C(n+1)^a$ for every $n\ge1$ with
$0<c\le C<\infty$? Both questions remain unanswered by this construction.

\subsection*{Approximation on finite sets}
The strong operator topology tests operators on finite sets of
vectors. Since $k_{j,h}>d_{r_j+1}$ for every $h$, \eqref{choice}
and approximation of the coefficients give, for every $N\ge0$,
\[
 \overline{\{T^k:k\ge N\}}^{\,\mathrm{SOT}}
      =\overline{\{q(T):q\in\C[z]\}}^{\,\mathrm{SOT}} .
\]
One inclusion follows from the common time in \eqref{choice},
the other from the fact that powers are polynomials. For a fixed
polynomial and a prescribed sequence of vectors one can even
choose increasing times, approximating on the first $m$ vectors
to within $1/m$ at step $m$. In particular zero lies in the
strong closure of each tail. Yet a strongly convergent sequence of powers has
bounded norms by uniform boundedness and hence bounded exponents
by \eqref{growth}. It takes only finitely many values and is
therefore eventually constant.

\subsection*{Two kinds of adjoint orbit}
In \cite[Theorem~A]{B} every nonzero vector is hypercyclic for both
the operator and its adjoint. How much of this property persists
in the presence of the terminal shifts?

\begin{proposition}\label{adjoint}
For $1<p\le2$ there is a dense linear subspace of $X^*$ whose
nonzero members are hypercyclic for $T^*$. At $p=1$ no orbit
of $T^*$ is norm dense. For every $1\le p\le2$ there is a
functional $y\in X^*$ for which $\norm{(T^*)^k y}\to\infty$.
\end{proposition}
\begin{proof}
We use the complex-linear dual, so $g(T)^*=g(T^*)$.
How should a functional on a finite block be extended to the
next one? At a separation the vector is divided equally between
the two copies in the $\ell^p$ norm. We divide the functional
equally in the $\ell^{p'}$ norm, as in the dual embeddings of
\cite[Section~2.3]{MG}. \phantomsection\label{sym:dual}More precisely, let $b_l$ be
the number of copies at step $l$, either one or two. With the
insertions and projections of Lemma~\ref{transfer} put
\[
 V_l=b_l^{-1/p}\sum_b J_{l,b},\qquad
 U_l f=b_l^{-1/p'}\sum_b fQ_{l,b}\quad(f\in K_l^*) .
\]
The disjoint copies give $\norm{U_l f}=\norm f$, also for
$p'=\infty$. Since $Q_{l,b}J_{l,c}$ is zero for $b\ne c$
and the identity for $b=c$, we get
$V_l^*U_l=b_l^{1-1/p-1/p'}I=I$. Write $U_{m,n}=U_{m-1}\cdots U_n$ for $m>n$ and
$U_{n,n}=I$. \phantomsection\label{sym:extension}Define $I_n:K_n^*\to X^*$ by
\[
       (I_n f)(\iota_m z)=(U_{m,n}f)(z)
                   \qquad(m\ge n,\ z\in K_m).
\]
The identity $V_m^*U_m=I$ gives consistency under the embeddings.
The functional has norm at most $\norm f$ on the dense union
and attains this norm on the unit ball at level $n$.
Thus $I_n$ is an isometry and $I_{n+1}U_n=I_n$.

First suppose $1<p\le2$. The increasing union
$Y=\bigcup_n I_nK_n^*$ separates points of $X$. Indeed for
$\norm x=1$ take $\norm{x-\iota_n z}<1/4$ and a unit $f$ with
$f(z)=\norm z$. Then $|(I_n f)(x)|>1/2$. By reflexivity of
$X$, a proper norm closure of $Y$ would have a nonzero
annihilator in $X$, by Hahn--Banach. Thus $Y$ is dense. For $p=2$ this is precisely the original
union of finite spaces under the Riesz identification, since
the vector and dual embeddings then have the same factors.

The comparison is a direct sum on the copies, so
$g(D_{l+1})^*U_l=U_l g(T_l)^*$. Taking adjoints in the
full estimate \eqref{lowpoly} gives
\[
 \norm{g(T_{l+1})^*U_l-U_lg(T_l)^*}
       \le\eta_l|g|_0\qquad(\deg g\le d_l).
\]
Telescoping for $m\ge n$ and $\deg g\le d_n$ yields
\[
 \norm{g(T_m)^*U_{m,n}-U_{m,n}g(T_n)^*}
              \le(\tau_n-\tau_m)|g|_0 .
\]
Evaluate $g(T)^*I_nf-I_n g(T_n)^*f$ on $\iota_m z$. Replacing
$g(T)\iota_m z$ by $\iota_m g(T_m)z$ costs at most
$\tau_m|g|_0\norm f\norm z$ by \eqref{limitcopy}. What remains
is the last operator difference applied to $f$ and evaluated
at $z$. Density gives
\begin{equation}\label{adjcopy}
     \norm{g(T)^*I_n-I_n g(T_n)^*}\le\tau_n |g|_0 .
\end{equation}

Fix $0\ne y\in Y$ and an enumerated polynomial $q$.
Consider the cycles with $q_j=q$. For $n=r_j+1$ sufficiently
large we have $y=I_n f$ and $\deg q\le d_n$. We need only the
first conversion. A bound on $S^{c_j}$ restricted to the old
copy alone would leave open what the other coordinates send
into that copy. This is why the estimate on the whole space
in the proof of Lemma~\ref{convert} matters. With $S=T_{n+1}$,
\eqref{ce} gives $\norm{S^{c_j}-A}\le\epsilon_j$. The operator
$A$ leaves both the old copy and its coordinate complement
invariant, so $A^*U_n=U_nq(T_n)^*$ and
$\norm{(S^*)^{c_j}U_n-U_nq(T_n)^*}\le\epsilon_j$.
Since $c_j<d_{n+1}$ and $I_{n+1}U_n=I_n$, applying
\eqref{adjcopy} at levels $n+1$ and $n$ gives
\[
 \norm{((T^*)^{c_j}-q(T)^*)y}
     \le(\tau_{n+1}+\epsilon_j+\tau_n|q|_0)\norm y\longrightarrow0 .
\]
If the closed linear span of the adjoint orbit of $y$ were proper,
reflexivity and Hahn--Banach would again supply a nonzero
annihilator in $X$. The annihilator of that span is closed and contained in $\ker y$.
It is $T$-invariant since $((T^*)^k y)(Tx)=((T^*)^{k+1}y)(x)$. This contradicts
density of every nonzero orbit of $T$. Hence the polynomial
orbit of $y$ is dense in $X^*$. Approximating its coefficients
by complex rationals as in Section~\ref{final} proves that $y$
is hypercyclic for $T^*$.

For $p=1$, the space $X^*=L^\infty(0,1)$ is nonseparable,
since the indicators of $(0,t)$, $0<t<1$, have pairwise
distance one. An orbit is countable.

\smallskip
It remains to produce an escaping orbit for all $1\le p\le2$.
The input $f_k$ giving growth changes with $k$, but in a
single terminal copy every one of these inputs reaches the
same $f_0$ at its respective time. We can therefore prescribe
one value of a functional to cover a whole interval of times.
We take intervals growing fast enough that even after division
by the interval number the gains tend to infinity.

Put $j_m=2^m$, $m\ge1$, and let $z_m$ be
the image in $X$ of $f_0$ in the first terminal copy at cycle
$j_m$. Each new terminal copy is disjoint from the embedded old
space. Adding the last term of a finite sum therefore gives,
by induction, $\norm{\sum a_m z_m}^p=\sum |a_m|^p$.
The prescription $y(z_m)=1/m$ defines a bounded functional on
their span, by H\"older's inequality, since
$(1/m)\in\ell^{p'}$ for $2\le p'\le\infty$. Extend it to $X$ by Hahn--Banach.
For $2^{m-1}<k\le2^m$ let $v$ be the image of $f_k$ in the same
copy. Then $\norm v=1$ and \eqref{limitcopy} gives
$\norm{T^k v-w_k z_m}\le\tau_{5j_m}$. It follows that
\[
 \norm{(T^*)^k y}\ge |y(T^k v)|
     \ge \frac{w_k}{m}-\tau_{5j_m}\norm y\longrightarrow\infty ,
\]
since $w_k^p\ge 2^{m-1}/(1+\log(2^m+1))$.
\end{proof}

Give $\cB(X)$ the topology of strong convergence of the operators
on $X$ and their adjoints on $X^*$. At $p=2$ this is the
strong-star topology. Every tail of the powers is closed in
this topology. Indeed, for any operator $A$ outside the tail,
the neighborhood $\{B:\norm{(B^*-A^*)y}<1\}$ with the escaping
vector $y$ meets the tail in a finite set. Removing those finitely
many points gives a neighborhood disjoint from the tail.

\Needspace{22\baselineskip}
\subsection*{The spectrum}
For the operator of \cite[Theorem~A]{B}, the spectrum and the
Fredholm essential spectrum are the closed unit disk.
Here the last copy of a terminal shift supplies approximate
eigenvectors throughout that disk. Write $\sigma_e(T)$ for
the set of $\lambda$ for which $T-\lambda I$ fails to be
Fredholm, that is, fails to have closed range with both kernel
and cokernel finite dimensional.

\begin{proposition}\label{spectrum}
$\sigma(T)=\sigma_e(T)=\{\lambda\in\C:|\lambda|\le1\}$.
\end{proposition}
\begin{proof}
In \eqref{limitnorm} take $g=z^{d_n}$. Since $T_n^{d_n}=0$,
\[
            \norm{T^{d_n}}\le2(d_n+1)^{1/p}+\tau_n .
\]
Taking $d_n$th roots and using the spectral radius formula
gives $r(T)\le1$.

Fix $|\lambda|\le1$. In the last copy of $B_j$ at level $5j$
the vector $f_0$ has no outgoing link. To cancel the coefficient
of $f_i$ in $(B_j-\lambda I)x$ we need the next coefficient
to be $\lambda w_i/w_{i+1}$ times the current one. Thus take
\[
 x_j=\sum_{i=0}^j\frac{\lambda^i}{w_i} f_i,\qquad
 (T_{5j}-\lambda I)x_j=-\frac{\lambda^{j+1}}{w_j}f_j.
\]
We have $\norm{x_j}\ge1$. By \eqref{limitcopy}, the unit vectors
$v_j=\iota_{5j}x_j/\norm{x_j}$ satisfy
\[
          \norm{(T-\lambda I)v_j}\le w_j^{-1}+\tau_{5j}
                                 \longrightarrow0,
\]
since $w_j^p\ge(j+1)/(1+\log(j+1))$. Thus $T-\lambda I$ is
not bounded below. If its kernel contained a nonzero vector,
it would contain that vector's dense orbit and hence all of $X$.
This would make $T$ scalar, with each orbit confined to a line.
Thus the kernel is zero. If the range were closed, the
bounded inverse theorem applied onto that range would give a
lower bound. So $\lambda\in\sigma_e(T)\subseteq\sigma(T)$.
\end{proof}

\clearpage
\section*{Notation used in the construction}\label{notation}
\begingroup
\small
\setlength{\tabcolsep}{3pt}
\renewcommand{\arraystretch}{1.18}
\newcommand{\noteref}[2]{\hyperref[sym:#2]{\S\ref*{#1}, p.~\pageref*{sym:#2}}}
\newcommand{\notegroup}[1]{\multicolumn{3}{@{}l}{\itshape #1}\\[1pt]}
\noindent
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}llr@{}}
\hline
\textsc{Symbol} & \textsc{Meaning} & \textsc{Definition}\\
\hline
\notegroup{Growth, shifts and return times}
$\norm A_\mu,\ \norm A_e$
 & $\inf_{\codim M<\infty}\norm{A|_M}$ for closed $M$, and $\inf_{K\ {\rm compact}}\norm{A-K}$
 & \noteref{intro}{norms}\\
$p,\ \Phi$
 & $1\le p\le2$, $\Phi$ nondecreasing, $1\le\Phi(n)\le1+\log n$, $\Phi(n)\to\infty$
 & \noteref{intro}{loss}\\
$k_h$
 & $c+hL$, $1\le h\le R$, with $1\le c\le L$
 & \noteref{means}{times}\\
$\mathcal M(A)$
 & $\mathcal M(A)^p=\sup_{\norm x\le1}\sum_{h=1}^R\pi_h\norm{A^{k_h}x}^p$ for probabilities $\pi_h$
 & \noteref{means}{mean}\\
$H_R,\ \pi_h$
 & $H_R=\sum_{a=1}^R1/a$, chosen weights $\pi_h=1/(hH_R)$
 & \noteref{means}{harmonic}\\
$w_i$
 & Product of shift weights, $w_i^p=(i+1)/\Phi(i+1)$ for $i\ge0$
 & \noteref{means}{product}\\
$B_N$
 & $B_N f_0=0$, $B_N f_i=(w_i/w_{i-1})f_{i-1}$ for $1\le i\le N$
 & \noteref{means}{shift}\\[5pt]
\notegroup{Finite blocks and polynomial tests}
$(K,t,e),\ d$
 & $K=\ell^p_d$, $d\ge3$, $\norm e=1$, $t^d=0$, $e,te,\ldots,t^{d-1}e$ a basis
 & \noteref{chains}{block}\\
$J,\ Q$
 & Insertion of a coordinate copy and projection back, $QJ=I$
 & \noteref{chains}{copy}\\
$|g|_0,\ |g|_{1/p}$
 & $|g|_a=\sum_k(k+1)^a|g_k|$ for $a=0,1/p$ and $g(z)=\sum_k g_kz^k$
 & \noteref{chains}{coeff}\\
$\cT(t)$
 & $\{g\in z^2\C[z]:\deg g<d,\ |g|_{1/p}\le1,\ \norm{g(t)}\le1\}$
 & \noteref{chains}{tests}\\
$S,\ D$
 & New operator and direct sum, $\norm{S^k-D^k}\le\eta$ for $0\le k\le d$
 & \noteref{chains}{enlarge}\\
$\rho,\ M_t,\ \delta_d(\eta)$
 & $\rho=2^{1/d}$, $M_t=\max(2,\norm t)$, $\delta_d(\eta)=\eta/(d(M_t+1)^d)$
 & \noteref{chains}{short}\\
$h_{r,i},\ \phi_{r,i}$
 & Chain vector and new unit coordinate vector at $(r,i)$
 & \noteref{chains}{bases}\\
$P$, head, gap
 & Row length, initial segment of a row and remaining segment
 & \noteref{chains}{row}\\
$J_\pm,\ Q_\pm$
 & Insertions and projections for the two copies in a separation
 & \noteref{sep}{two}\\
$Z_\lambda$
 & $S^P/\lambda$, the approximation to $Z$ used for separation
 & \noteref{sep}{rescale}\\
$b_r,\ G_r$
 & $b_r=(m-r)/(m-1)$, $G_r=\Gamma\vartheta^{r-1}$ for $1\le r\le m$, $G_0=\Gamma$
 & \noteref{conv}{taper}\\
$\widehat q_j$
 & Coefficient of $z^j$ in $q$, with zero coefficients allowed
 & \noteref{conv}{qcoeff}\\
$p'$
 & Conjugate exponent, $1/p+1/p'=1$, with $p'=\infty$ at $p=1$
 & \noteref{conv}{exponent}\\
$C_q$
 & $\norm{U^{k_h}}\le C_q$ in \eqref{manyest}, with $C_q$ depending only on $q$
 & \noteref{conv}{individual}\\[5pt]
\notegroup{Cycles, levels and the limit}
$q_j,\ r_j$
 & Target polynomial and first new level $r_j=5(j-1)+1$ in cycle $j$
 & \noteref{tower}{cycle}\\
$(K_n,T_n,e_n),\ d_n$
 & Block at level $n$ and its dimension $d_n=\dim K_n$
 & \noteref{tower}{level}\\
$V_n,\ D_{n+1}$
 & Isometry $K_n\to K_{n+1}$ and comparison direct sum on $K_{n+1}$
 & \noteref{tower}{step}\\
$\eta_n,\ \tau_n$
 & Tolerance $\eta_n=2^{-n-6}$ in \eqref{low} and tail $\tau_n=\sum_{l\ge n}\eta_l=2^{-n-5}$
 & \noteref{tower}{tail}\\
$\alpha_j,\ \zeta_j$
 & Tolerances in \eqref{splitgoal} at the first and second separations
 & \noteref{tower}{tolerances}\\
$\mu_j$
 & Lower bound for the pairing in Lemma~\ref{split}(2) on $K_{r_j}$
 & \noteref{tower}{pairing}\\
$\epsilon_j$
 & $\min(\eta_{r+1},\eta_{r+2})$ for short powers in both conversions, $r=r_j$
 & \noteref{tower}{conversion}\\
$V_{m,n},\ \iota_n$
 & $V_{m,n}=V_{m-1}\cdots V_n$ ($m>n$), $\iota_n:K_n\to X$, $\iota_m V_{m,n}=\iota_n$
 & \noteref{tower}{limit}\\
$X,\ T$
 & $X=\overline{\bigcup_n\iota_n K_n}$, $T\iota_n x=\lim_{m\to\infty}\iota_m T_m V_{m,n}x$ for $x\in K_n$
 & \noteref{tower}{operator}\\[5pt]
\notegroup{Copies, approximation by powers and the adjoint}
$\Omega,\ H,\ \E$
 & Paths from $r=r_j$ to $N=5l$ ($l\ge j$), $H=|\Omega|$, uniform mean on $\Omega$
 & \noteref{cyc}{paths}\\
$J_\omega,\ Q_\omega$
 & Insertion $K_r\to K_N$ along $\omega$ and projection $K_N\to K_r$
 & \noteref{cyc}{pathmaps}\\
$W_\omega,\ Y_\omega$
 & $W_\omega v=H^{1/p}Q_\omega v$, $Y_\omega y=H^{1/p'}yJ_\omega$ for $v\in K_N$, $y\in K_N^*$
 & \noteref{cyc}{pullbacks}\\
$\mathcal A$
 & $\sum_{\omega\in\Omega}J_\omega A_\omega Q_\omega$ on $K_N$, with $A_\omega\in\cB(K_r)$
 & \noteref{cyc}{assembly}\\
$J_{n,b},\ Q_{n,b}$
 & Insertion and projection for copy $b$ of $K_n$ in $K_{n+1}$
 & \noteref{cyc}{coordinate}\\
$k_{j,h},\ \pi_{j,h}$
 & $c_j+hL_j$ and $1/(hH_{R_j})$, respectively, for $1\le h\le R_j$
 & \noteref{final}{cyclemean}\\
$K_q$
 & $\mathcal M(T)\le K_q$ for every cycle with $q_j=q$ by \eqref{meanfinal}
 & \noteref{final}{bound}\\
$E_j(x)$
 & $\big(\sum_{h=1}^{R_j}\pi_{j,h}\norm{(T^{k_{j,h}}-q(T))x}^p\big)^{1/p}$ when $q_j=q$
 & \noteref{final}{error}\\
$U_n,\ U_{m,n}$
 & Isometry $K_n^*\to K_{n+1}^*$, $V_n^*U_n=I$, $U_{m,n}=U_{m-1}\cdots U_n$ ($m>n$)
 & \noteref{consequences}{dual}\\
$I_n$
 & Isometric extension $K_n^*\to X^*$ satisfying $I_{n+1}U_n=I_n$
 & \noteref{consequences}{extension}\\
\hline
\end{tabular*}
\par
\endgroup
\clearpage

\Needspace{12\baselineskip}
\section*{AI Declaration}
I have described in Section 1 how ChatGPT (Astra) came to play a valuable role in the final stages of this investigation.


\begin{thebibliography}{99}
\bibitem{Anthropic}
Claude (Anthropic), \emph{A counterexample to the invariant subspace problem on
$\ell^2$}, \href{https://hexagonmath.org/2612.00240v1}{Hexagon 2612.00240v1} (2026).
\bibitem{Au}
J.-M. Aug\'e, \emph{Orbits of linear operators and Banach space geometry},
Studia Math. \textbf{212} (2012), no.~1, 21--39.
\href{https://doi.org/10.4064/sm212-1-2}{doi:10.4064/sm212-1-2}.
\bibitem{B}
C. Badea, F. Calderaro, W. Noor and L. Viana Reis,
\emph{A Hilbert space counterexample to the invariant subset problem},
\href{https://arxiv.org/abs/2612.17942v1}{arXiv:2612.17942v1} (2026).
\bibitem{Btwo}
C. Badea, F. Calderaro, W. Noor and L. Viana Reis,
\emph{A Hilbert space counterexample to the invariant subset problem},
\href{https://arxiv.org/abs/2612.17942v2}{arXiv:2612.17942v2} (2026).
\bibitem{BBMP}
T. Berm\'udez, A. Bonilla, V. M\"uller and A. Peris,
\emph{Ces\`aro bounded operators in Banach spaces},
J. Anal. Math. \textbf{140} (2020), 187--206.
\href{https://doi.org/10.1007/s11854-020-0085-8}{doi:10.1007/s11854-020-0085-8}.
\bibitem{GL}
Y. Golovanov, \emph{Linear growth and recurrence on a real Hilbert
space}, preprint\footnote{The present paper can be read independently of this manuscript. The author will gladly provide an electronic copy of the manuscript by \href{mailto:golovanov@ammoc.org}{email} upon request.}
\bibitem{G}
Y. Golovanov, \emph{Power bounded operators without nontrivial closed
real invariant subspaces},
\href{https://hexagonmath.org/2612.05081v1}{Hexagon 2612.05081v1} (2026).
\bibitem{MG}
D. Mathur and D. Gupta, \emph{Quasinilpotent counterexamples to the invariant
subspace problem on reflexive $L^p$ spaces},
\href{https://arxiv.org/abs/2612.12033v2}{arXiv:2612.12033v2} (2026).
\bibitem{M}
V. M\"uller, \emph{Orbits of operators}, in
\emph{Advanced Courses of Mathematical Analysis I},
World Scientific, 2004, pp.~53--79.
\href{https://doi.org/10.1142/9789812702371_0003}{doi:10.1142/9789812702371\_0003}.
\bibitem{Mr}
V. M\"uller, \emph{Orbits of operators},
\href{https://users.math.cas.cz/~muller/cadiz1.pdf}{author's online text}.
\bibitem{MV}
V. M\"uller and J. Vr\v{s}ovsk\'y, \emph{Orbits of linear operators
tending to infinity}, Rocky Mountain J. Math. \textbf{39} (2009),
no.~1, 219--230.
\href{https://doi.org/10.1216/RMJ-2009-39-1-219}{doi:10.1216/RMJ-2009-39-1-219}.
\bibitem{Read}
C.~J. Read, \emph{The invariant subspace problem for a class of Banach
spaces, 2: Hypercyclic operators}, Israel J. Math. \textbf{63} (1988),
no.~1, 1--40. \href{https://doi.org/10.1007/BF02765019}{doi:10.1007/BF02765019}.
\bibitem{RS}
Sz.~Gy. R\'ev\'esz and Y. Sarantopoulos, \emph{Plank problems, polarization
and Chebyshev constants}, J. Korean Math. Soc. \textbf{41} (2004),
no.~1, 157--174.
\href{https://doi.org/10.4134/JKMS.2004.41.1.157}{doi:10.4134/JKMS.2004.41.1.157}.
\end{thebibliography}
\end{document}